\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{mathptmx}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage[letterpaper,hmargin=0.98in,vmargin=0.94in]{geometry}
\usepackage{fancyhdr}

\usepackage{enumitem}
\usepackage{microtype}
\numberwithin{equation}{section}

\usepackage[dvipsnames]{xcolor}
\usepackage[colorlinks=true,linkcolor=blue!50!black,citecolor=blue!50!black,urlcolor=blue!50!black]{hyperref}

\usepackage{orcidlink}
\allowdisplaybreaks[1]
\makeatletter
\renewcommand{\paragraph}{\@startsection{paragraph}{4}{\z@}%
  {1.6ex \@plus .5ex \@minus .2ex}{-1em}{\normalfont\normalsize\bfseries}}
\makeatother
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\one}{\mathbf 1}
\newtheorem{problem}[theorem]{Problem}
\newcommand{\e}{\mathrm e}
\newcommand{\eps}{\varepsilon}
\newcommand{\dd}{\,\mathrm d}
\newcommand{\vp}{\varphi}
\newcommand{\R}{\mathbb R}

\newcommand{\Sg}{\mathfrak S(N)}
\newcommand{\Ip}{\mathcal I}

\newcommand{\Pl}{P^-}
\newcommand{\Res}{\mathcal E}
\newcommand{\K}{\mathcal K}
\newcommand{\HH}{\mathcal H}
\newcommand{\Z}{\mathbb Z}
\newcommand{\ph}{\Phi}
\newcommand{\bll}{\ll_{\varepsilon}}
\newcommand{\pr}{\mathrm{prim}}
\newtheorem{example}[theorem]{Example}

\title{Poisson Frequencies in a Signed Sieve\\for Binary Goldbach}
\hypersetup{pdftitle={Poisson Frequencies in a Signed Sieve for Binary Goldbach},pdfauthor={Muhamad Wakid},pdfsubject={Analytic number theory}}
\author{Muhamad Wakid~\orcidlink{0009-0008-6274-778X}}
\date{December 2026}
\begin{document}
\maketitle
\thispagestyle{fancy}
\begin{abstract}
For a fixed even integer $N$, Poisson summation on $ab+cd=N$ gives a signed series indexed by $k\in\mathbb Z$. We bound sparse sets of modes by counting near coincidences of rational slopes in a fourth moment. For intervals of modes, summing the geometric progression first gives a sampling bound independent of interval length. For products of prime intervals, a trilinear estimate of Bettin and Chandee and the fourth moment give a power saving for any $N^{1/156}$ nonzero modes of polynomial size, uniformly in their location, with a common weight of bounded variation in $k\bar c/a$.

For the application to a Liouville-weighted form of Chen's sieve, we use the zero-free half-plane $\Re s>7/8$ for Dirichlet $L$-functions and zero-density estimates. We remove the nonprimitive modes in aggregate and all modes $1\le |k|\le N^\kappa$ for fixed $0<\kappa<1/132$. Write $X_N=\mathfrak S(N)N/(\log N)^2$. If the central Goldbach count is $o(X_N)$ along a sequence, then for each sufficiently large target in the sequence one cell has more than $N^{1/156}$ distinct $k>0$ with positive weighted contributions. An upper limit of at most $0.33$ for the remaining signed sum divided by $X_N$ would imply at least $0.0014X_N$ ordered central representations for all sufficiently large even $N$. This upper bound remains open.
\end{abstract}
{\small\noindent\textit{MSC2020.} Primary 11P32. Secondary 11N35, 11L07, 11M26, 11P55.\par
\par}
\setlength{\abovedisplayskip}{7pt plus 2pt minus 2pt}
\setlength{\belowdisplayskip}{7pt plus 2pt minus 2pt}

\section{Introduction}\label{intro}
The linear sieve can detect a prime plus an integer with few prime factors. Distinguishing a prime from a product of two primes requires information about the parity of the number of factors. We study a signed sum in which this distinction is explicit. After a switch, one class of triples cancels exactly. We then introduce divisor weights so that both summands in the remaining correlation are composite. This gives two short divisors and a family of progressions in the complementary factors.

The central analytic question is how to sum the nonzero Poisson frequencies of these progressions. For an individual pair of divisors, the bound for a geometric sum depends on the distance of the phase to an integer. In our problem the two divisibilities defining the progression determine this distance. We use this fact for intervals of frequencies. For sparse sets a different argument counts near coincidences of two ratios of short factors.

\subsection{Two estimates for a fixed target}
Put $T=\log N$, $L=\log T$, $e(t)=\exp(2\pi it)$ and $\Ip=[N/L,N-N/L]$. A sum over $\Ip$ is over its integer points. Let $A\ge C\ge1$, $AC\ll N^{1-2\xi}$ for some fixed $\xi>0$, and let $\alpha(a),\gamma(c)$ be bounded sequences on $a\asymp A$, $c\asymp C$. The smooth real-valued function $W$ is supported in $[1/L,1-1/L]$, with bounded supremum and each fixed derivative bounded by a power of $T$. For $(a,c)=1$ put
\begin{align}
 \ph_{a,c}(x)&=N\bar a/c-x/(ac),\qquad a\bar a\equiv1\pmod c,\label{phi}\\
 \K_b(k;F,G)&=\int_\R W(x/N)
  \sum_{(a,c)=1}\frac{\alpha(a)\gamma(c)}{ac}F(x/a)G((N-x)/c)
  b_{a,c,k}e(k\ph_{a,c}(x))\dd x .\label{object}
\end{align}
The multipliers $|b_{a,c,k}|\le1$ are independent of $x$. Write $\K=\K_1$. A modular fraction with denominator one is zero in $\R/\Z$. A power saving below means an estimate $O(N^{1-\eta})$ for some $\eta>0$ depending at most on the fixed parameters and margins.
\begin{theorem}[Arbitrary sparse sets]\label{sparse}
Suppose $\|F\|_\infty+\|G\|_\infty\ll N^{o(1)}$. For any set $\HH$ of $H$ nonzero integers of polynomial size,
\begin{equation}\label{main}
 \boxed{\quad \frac1N\sum_{k\in\HH}|\K_b(k;F,G)|
 \bll N^\eps\left\{
 \sqrt{\frac HC}+
 \left(\frac{H^2}{A}+\frac{H^4}{AC}+\frac{H^3 AC}{N}\right)^{1/4}
 \right\}.\quad}
\end{equation}
\end{theorem}
Only bounded measurability of $F,G$ is needed here. Write $p=\log_N A$, $r=\log_N C$. With a fixed strict margin the estimate saves a power when
\begin{equation}\label{crit}
 H\le N^\kappa,\qquad \kappa<\min\{r,\ p/2,\ (p+r)/4,\ (1-p-r)/3\}.
\end{equation}
In particular one can select the $H$ largest integrated coefficients within any polynomial range. In a dyadic band $|k|\asymp K$, Proposition~\ref{band} replaces the last term under the fourth root by $H^4(AC/N)(C^{-1}+K^{-1})$.

For each short pair let $J_{a,c}$ be an interval of integers of length $\le N^{O(1)}$. Write $\mathcal T_J(f,g)$ for \eqref{object} with $b=1$ and the exponential replaced by $\sum_{k\in J_{a,c}}e(k\ph_{a,c}(x))$. Use the Fourier transform $\widehat f(t)=\int_\R f(y)e(-yt)\dd y$ and its $L^2$ extension. Functions with Fourier transform supported on a compact interval are taken in their continuous representatives.

\begin{theorem}[Signed intervals]\label{sample}
For $f,g\in L^2(\R)$ with Fourier transforms supported in $[-1/2,1/2]$,
\begin{equation}\label{kernel}
 |\mathcal T_J(f,g)|\ll N^{o(1)}\sqrt{AC}\,\|f\|_2\|g\|_2 .
\end{equation}
\end{theorem}
Thus one can replace one of the functions by an approximation in $L^2$ without multiplying the error by the length of the interval. Its endpoints can depend on both short divisors.

\subsection{Application to the signed sieve}
Let $R_c(N)$ count the ordered prime pairs of sum $N$ with both primes in $\Ip$. Put
\begin{equation}\label{scale}
 \Sg=\prod_{\ell\mid N}\frac{\ell}{\ell-1}
 \prod_{\ell\nmid N}\left(1-\frac1{(\ell-1)^2}\right),\qquad X_N=\Sg N/T^2 ,
\end{equation}
where both products run over primes. The singular series is bounded below by a positive absolute constant for even $N$.

The sieve uses a direct count of a prime plus a rough integer and a switched count of a product of three primes plus a rough integer. In $D'$ we subtract half the switched count from the direct weighted count. In $E'$ we insert the Liouville function of the rough integer in each count before subtracting. Section~\ref{sieve} gives the precise weights. Since $1-(-1)^{\Omega(m)}$ vanishes for even $\Omega(m)$, the difference $D'-E'$ isolates the desired prime contribution up to an explicit nonnegative loss.

Take $0<\theta\le0.005$, $0<\xi<1/12$. A cell is a Cartesian product of prime intervals specifying the prime factors of $a,b,c,d$. Section~\ref{cell} constructs the cells and their signed coefficients $w_j$. Their scales, after orienting the larger short scale first, satisfy
\begin{equation}\label{scales}
 N/L\ll AB,CD\ll N,\qquad
 N^{1/3}/L\ll A\ll N^{1/2-\xi},\qquad
 N^{1/10}/L\ll C\le A .
\end{equation}
Sections~\ref{input} and \ref{trimsection} define the centered long factors $F^\circ_j,G^\circ_j$. Fix $0<\kappa<1/132$. We call $k$ primitive for $(a,c)$ if $(k,ac)=1$. In each cell use the multiplier
\begin{equation}\label{mask}
 b^*_{a,c,k}=\one_{(k,ac)=1}\,M_*(k\bar c/a),
\end{equation}
where $M_*$ is the smooth periodic function of Section~\ref{joint} which vanishes near specified small-denominator rationals. An admissible choice uses the two centers $0,1/2$ only. Define
\begin{equation}\label{newsum}
 \Res_N^\circ(\theta,\xi)=\sum_j w_j
 \sum_{|k|>N^\kappa}\K_{b^*,j}(k;F^\circ_j,G^\circ_j).
\end{equation}
Here $\K_{b^*,j}$ denotes \eqref{object} with the data of cell $j$. The series converges absolutely for fixed $N$. The prime indicators, the cell weights and $W$ are real. The spectral cuts and $M_*$ are even, so the terms at $k$ and $-k$ are conjugates and \eqref{newsum} is real.

\begin{theorem}[Fixed-target reduction]\label{target}
Use the analytic inputs of Section~\ref{density} for the frequency representation. Let $D',E'$ be the unsigned and signed sums in \eqref{DE}, and let $c_-$ be given by \eqref{cminus}. As $N$ tends to infinity through even integers,
\begin{align}
 2R_c(N)&\ge D'-E',\qquad D'\ge(0.344740-o(1))X_N,\label{twobounds}\\
 E'&=c_-X_N+\Res_N^\circ(\theta,\xi)
  +O(\sqrt\theta X_N)+O_\theta(\xi X_N)+o_{\theta,\xi}(X_N),
 \qquad c_-<0.011934 .\label{reduction}
\end{align}
The implied constant in the first error term of \eqref{reduction} is independent of $\theta,\xi$. In \eqref{newsum} the terms satisfying
$\big||k|-(a+c)/2\big|\le N^{0.21}$
inside the sum over short pairs contribute $O_J(N^{-J})$ for every fixed $J$. By Proposition~\ref{unequal} one may discard up to $N^{1/8}$ additional modes at $|k|\asymp A$ in each cell. In each cell one may further discard any $N^{1/156}$ modes of polynomial size, or any set satisfying \eqref{crit} with a fixed margin, at a power-saving cost. The choice may depend on the integrated coefficients.
\end{theorem}

\begin{corollary}[A sufficient inequality]\label{suff}
Write
\begin{equation}\label{goal}
 \mathcal B=\limsup_{\theta\downarrow0}\limsup_{\xi\downarrow0}
 \limsup_{\substack{N\to\infty\\2\mid N}}
 \frac{\Res_N^\circ(\theta,\xi)}{X_N}.
\end{equation}
Then $\liminf_{2\mid N,\ N\to\infty}2R_c(N)/X_N\ge 0.332806-\mathcal B$.
In particular, $\mathcal B\le0.33$ would imply $R_c(N)\ge0.0014X_N$ for all sufficiently large even $N$.
\end{corollary}
\begin{proof}
Divide \eqref{twobounds} by $X_N$, use \eqref{reduction} and take the limits in the order in \eqref{goal}. The difference $0.344740-0.011934$ is $0.332806$. If $\mathcal B\le0.33$, then
\[
 \liminf_{\substack{N\to\infty\\2\mid N}}\frac{R_c(N)}{X_N}
 \ge\tfrac12(0.332806-0.330)=0.001403>0.0014 .
\]
The strict margin gives the stated bound for all sufficiently large even $N$.
\end{proof}
The bound $\mathcal B\le0.33$ remains open. Equation~\eqref{invariant} identifies $\mathcal B$ with the normalized arithmetic remainder, so the numerical implication follows from the sieve inequality. The frequency representation also gives the necessary condition in Corollary~\ref{concentration} on the number and signs of the surviving terms.

\subsection{Relation to earlier work}
Chen's switching argument handles a prime and an almost prime by changing the sequence to which an upper sieve is applied \cite{chenorig,chen}. We retain the sign $(-1)^{\Omega}$, with $\Omega$ counting prime factors with multiplicity, in a second version of the same difference of sums. This gives the exact loss term in \eqref{diff}. Arneth~\cite{arneth} combines prime-factor marking with a Liouville projector for rough complements having at most three prime factors. Our direct sum allows more factors through the cutoff $N^{1/10}$. The switch cancels triples with a single marked factor, leaving the explicit nonnegative loss in \eqref{loss}.

The divisor tests in Papers I and II \cite{I,II} express Goldbach counts through a central M\"obius truncation and a signed correlation of composites. Here we begin with the direct and switched counts and derive a one-sided inequality independently of those papers.

Bettin and Chandee \cite{bc} estimate trilinear forms with Kloosterman fractions, including smooth perturbations of the phases. We use their theorem for small $k$ when $AC$ is close to $N$. Theorem~\ref{sparse} uses the $x$ integral, absorbing the inverse phases into bounded coefficients. Theorem~\ref{sample} permits a different use of the signs. A short interval in the spectrum of a long factor can be removed by estimating its Fourier energy. We use the zero-density estimates of Guth and Maynard \cite{gm} and Chen, Gupta and Li \cite{cgl}, together with the uniform zero-free half-plane of \cite{zero}. Section~\ref{density} specifies these inputs. Theorems~\ref{sparse}, \ref{sample} and \ref{BVsave} are independent of these three inputs.

The companion paper \cite{IR} studies sharp arcs in $k\bar c/a$ using a parity-preserving centering and an estimate uniform in the arc center. The present paper supplies the signed sieve and the estimates in the integer frequency $k$. No result of \cite{IR} is used in the proofs here.

\paragraph{Structure of the proof.}
Sections~\ref{fourth}--\ref{joint} treat one product of prime intervals and end with the frequency identity \eqref{jointestimate}. Sections~\ref{sieve}--\ref{balanced} construct the two sieve sums and reduce the signed one to rough composite pairs. In Section~\ref{cell} we partition these pairs and subtract a model from each long factor. The two mixed terms and the double model have the same main term. Section~\ref{onevar} evaluates it, and Section~\ref{end} identifies the remaining inequality.

\section{A fourth moment before separating the frequencies}\label{fourth}
Write $\tau(n)$ for the number of positive divisors of $n$, and $\|t\|$ for the distance of a real number $t$ to the nearest integer.

\begin{proof}[Proof of Theorem~\ref{sparse}]
Choose a unit complex multiplier for each $k$ to align the integrated values and absorb it in $b$. Put $y_a(x)=(A/a)\alpha(a)F(x/a)$, $z_v(x)=(C/v)\gamma(v)G((N-x)/v)$, and write $v$ for $c$. These functions are $O(N^{o(1)})$. By Cauchy--Schwarz in $(a,x)$, using the supremum bound for the first weight, the square of the normalized sum is bounded by $N^{o(1)}$ times
\begin{equation}\label{firstcs}
 \frac{1}{AC^2}\int_0^N\sum_{a\asymp A}
 \left|\sum_{\substack{v\asymp C\\(a,v)=1}}z_v(x)
 \sum_{k\in\HH} b_{a,v,k}e(k\ph_{a,v}(x))\right|^2\frac{\dd x}{N}.
\end{equation}
Expansion gives two pairs $(v,k),(w,l)$. The terms $kw=lv$ cost $\ll H N^{o(1)}/C$, since for fixed $k,w$ the number of $(l,v)$ is bounded by $2\tau(|kw|)$. For the rest keep $a,k,l$ together. Their sum at fixed $v,w$ is
\begin{equation}
 P_{v,w}(x)=\sum_{\substack{a\asymp A,\ k,l\in\HH\\kw\ne lv}}
 d_{a,v,w,k,l}\,e\left(-\frac{x}{a}(k/v-l/w)\right),\qquad |d_{a,v,w,k,l}|\le1 .
\end{equation}
The coefficients contain the inverse phases and the coprimality tests. Cauchy--Schwarz in $(v,w,x)$ bounds this part of \eqref{firstcs} by $N^{o(1)}$ times the square root of
\begin{equation}\label{moment}
 \frac{1}{A^2C^2}\sum_{v,w}\int_\R |P_{v,w}(x)|^2\psi(x/N)\frac{\dd x}N ,
\end{equation}
where $\psi$ is smooth, compactly supported, nonnegative and at least one on $[0,1]$. The removal of the $z$ weights at this step allows the $x$ integral to detect spacing.

Write $s=a/a'$, $t=w/v$, and $\Delta=N^\omega AC/N$. After expansion, rapid decay of $\widehat\psi$ restricts the count, up to negligible tails, to
\begin{equation}\label{inc}
 |(kt-l)-s(k't-l')|\ll\Delta,\qquad kt-l\ne0,\quad k't-l'\ne0.
\end{equation}
The variables $s,t$ lie in fixed compact subintervals of $(0,\infty)$. For reduced numerator and denominator of $s$ of size $U$ and those of $t$ of size $V$, the multiplicities are $O(A/U)$ and $O(C/V)$. Distinct reduced fractions in the first set are separated by $\gg U^{-2}$, and analogously in the second.

For use in either variable observe that
\begin{equation}\label{reciprocal}
 \sum_{t=m/n,\ m,n\asymp V}^{\rm reduced}
 \sum_{\substack{k,l\in\HH\\kt\ne l}}\frac1{|kt-l|}
 \ll N^{o(1)} H V^2 .
\end{equation}
For each nonzero integer $d=km-ln$ fix $k,m$. The product $ln=km-d$ is nonzero, so there are $O(N^{o(1)})$ possibilities. Multiply by $O(V/|d|)$ and sum.

For $U\ge V$ fix $t,k,l,k',l'$. The number of possible $s$ is $\ll 1+U^2\Delta/|k't-l'|$. By \eqref{reciprocal}, after multiplicities and normalization, this costs at most
\begin{equation}
 N^{o(1)}\left(\frac{H^4 V}{ACU}+\frac{H^3\Delta UV}{AC}\right).
\end{equation}
For $U<V$ instead fix $s,k,l,k',l'$ and count $t$. When $k-sk'\ne0$, the same argument gives the bound with $U,V$ interchanged in the first term. For $k=sk'$ fix $k,a'$ and use $ak'=a'k$ to obtain at most $N^{o(1)}$ choices for $(a,k')$. Given $l'$, the inequality $|l-sl'|\ll\Delta=o(1)$ permits at most one $l$. All such exceptional terms together cost $\ll N^{o(1)}H^2/A$ in \eqref{moment}.
Summing dyadic heights and taking the two square roots proves \eqref{main} since $\omega$ can be arbitrarily small. No oscillation in $N$ was used.
\end{proof}

\subsection{A refinement for a dyadic band}
The argument above counts the representations of a fixed product. When the frequencies have comparable absolute values, a second count keeps their size in the estimate.

\begin{proposition}[Exceptional modes in a band]\label{band}
Under the hypotheses of Theorem~\ref{sparse}, suppose $|k|\asymp K$ for every $k\in\HH$, with $K\ge1$. Then
\begin{equation}\label{bandest}
 \frac1N\sum_{k\in\HH}|\K_b(k;F,G)|
 \ll N^{o(1)}\left\{\sqrt{\frac HC}+
 \left(\frac{H^2}{A}+\frac{H^4}{AC}
 +\frac{H^4AC}{N}\left(\frac1C+\frac1K\right)\right)^{1/4}\right\}.
\end{equation}
\end{proposition}
\begin{proof}
We return to \eqref{inc}, using the same multiplicities and normalization as in \eqref{moment}.
For reduced $t=m/n$ at height $V$ the useful improvement is
\begin{equation}\label{recip}
 \sum_t\sum_{k,l\in\HH,\ kt\ne l}|kt-l|^{-1}
 \ll N^{o(1)} H^2 V(1+V/K).
\end{equation}
For fixed $k,l$, put $g_0=(k,l)$. A nonzero determinant $d=km-ln$ is a multiple of $g_0$. Solutions at a fixed $d$ differ by multiples of $(l/g_0,k/g_0)$, giving $O(1+Vg_0/K)$ choices. Sum $O(V/|d|)$ over these multiples.

For heights $U,V$ of $s,t$ the multiplicities are $O(A/U)$ and $O(C/V)$. If $U\ge V$ count $s$ by spacing, obtaining $O(1+U^2\Delta/|k't-l'|)$. After normalization \eqref{recip} gives
\[
 \ll N^{o(1)}H^4\left(\frac{V}{ACU}+
                  \frac{\Delta U}{AC}(1+V/K)\right).
\]
For $U<V$ count $t$ by spacing when $k-sk'\ne0$. Applying \eqref{recip} with $s$ and the pair $k',k$ gives the bound
\[
 \ll N^{o(1)}H^4\left(\frac{U}{ACV}+
                  \frac{\Delta V}{AC}(1+U/K)\right).
\]
When $k=sk'$, fixing $k,a'$ leaves $N^{o(1)}$ choices of $a,k'$ since $ka'=ak'$. For each $l'$ the inequality $|l-sl'|\ll\Delta$ leaves at most one $l$ for large $N$. The normalized count is $O(N^{o(1)}H^2/A)$. In both height ranges the other terms are bounded using $U\ll A$, $V\ll C$ and $C\le A$. Summation over heights and then the arbitrariness of $\omega$ prove \eqref{bandest}.
\end{proof}

\begin{corollary}\label{top}
If $C\gg N^{1/3}/L$, $A\ll N^{1/2-\xi}$ and $K\gg C$, any $H\le N^{1/8}$ modes in the band save a power.
\end{corollary}
\begin{proof}
The last term inside the fourth root of \eqref{bandest} is $O(H^4A/N)\ll N^{-\xi}$ and the first two are $O(LN^{-1/12}+L^2N^{-1/6})$. Also $H/C\ll LN^{-5/24}$.
\end{proof}
For example, at $A=C=N^{0.49}$ and $K\asymp A$, \eqref{bandest} permits $H\le N^{0.127}$. The unrestricted criterion \eqref{crit} requires an exponent below $1/150$ at the same scales.

\subsection{Proof of the sampling inequality}\label{geom}
\begin{proof}[Proof of Theorem~\ref{sample}]
The inner geometric sum has magnitude $\ll\min(M,1/\|\ph_{a,c}(x)\|)$ for $M\ge2$ bounding all the lengths. Majorize by a dyadic sum of $\lambda^{-1}\one_{\|\ph_{a,c}(x)\|\le\lambda}$ for $1/M\ll\lambda\le1$. The condition puts $x$ within $\lambda ac$ of an integer $n$ with $a\mid n$, $c\mid N-n$. Indeed $n\equiv aN\bar a\bmod ac$. Since $AC\ll N^{1-2\xi}$, both $n$ and $N-n$ are positive on the support for large $N$.

Apply Cauchy--Schwarz with this positive majorant and the measure $\dd x/(ac)$. For the first square put $x=n+z$. For fixed $a,n$ there are at most $\tau(N-n)$ choices of $c$. Thus this square, at one scale $\lambda$, is
\begin{equation}
 \ll \frac{N^{o(1)}}{\lambda AC}
 \sum_{a\asymp A}\int_{|z|\ll\lambda AC}
 \sum_{j\in\Z}|f(j+z/a)|^2\dd z
 \ll A N^{o(1)}\|f\|_2^2.
\end{equation}
The last sum equals $\|f\|_2^2$ by Parseval on the unit interval for $\widehat f(t)e(zt/a)$. Interchange the sides for $g$. The logarithmic number of scales is harmless.
\end{proof}
The lack of a factor $|J_{a,c}|$ is essential. Absolute values taken separately on the individual exponentials would lose this property.

\subsection{The top band with unequal short factors}
The unit spectral support in Theorem~\ref{sample} also gives a refinement when $C$ is smaller than the range of Corollary~\ref{top}.

\begin{proposition}\label{unequal}
Assume $A\ge C$, $A\gg N^{1/3}/L$, $C\gg N^{1/10}/L$, $A\ll N^{1/2-\xi}$, and $K\asymp A$. Suppose $F,G$ have the supremum bounds of Theorem~\ref{sparse}, spectral support in $[-1/2,1/2]$ and $L^2$ norms of polynomial size. For arbitrary admissible multipliers the sum over any $H\le N^{1/8}$ modes with $|k|\asymp K$ saves a power.
\end{proposition}
\begin{proof}
Interchange the two short indices in the first Cauchy--Schwarz step of \eqref{firstcs}, removing $G$ and keeping $W$ inside the square. Write $v,w\asymp A$ for the two copies of $a$ and $t=w/v$. The diagonal $kw=lv$ now costs $HN^{o(1)}/A$. The other terms contain
\[
 \int |W(x/N)|^2F(x/v)\overline{F(x/w)}
                  e\big(-x(kt-l)/(cw)\big)\,\frac{\dd x}{N}.
\]
The product of the two long factors has Fourier support in $[-O(1/A),O(1/A)]$. Its Fourier $L^1$ norm is at most polynomial by Cauchy--Schwarz on the two bounded supports. Thus we may impose
\begin{equation}\label{narrow}
                       |kt-l|\le C_0 C
\end{equation}
before the second Cauchy--Schwarz step. For a large enough fixed $C_0$, failure of \eqref{narrow} leaves a frequency gap $\gg1/A$ and smooth decay beats every power of $N$.

The normalized count in \eqref{moment} now has $s=c/c'$, $t=w/v$, heights $U\ll C$, $V\ll A$, the same inequality \eqref{inc} and restriction \eqref{narrow} on both pairs. When $k=sk'$, fixing $k,c'$ leaves $N^{o(1)}$ possibilities for $c,k'$, and fixing $l'$ leaves at most one $l$. For each $v$ only $O(C)$ integers $w$ satisfy \eqref{narrow}. The cost after division by $A^2C^2$ is $N^{o(1)}H^2/A$.

For $k\ne sk'$ count first by spacing in $s$ and then, independently, by spacing in $t$. In either count the term involving $\Delta$ is
$\ll N^{o(1)} H^4\Delta (U+V)/(AC)$ by \eqref{recip}, since $K\asymp A$. In the first count \eqref{narrow} allows only $O(1+CV^2/A)$ reduced $t$ at fixed $k,l$. In the second there are $O(U^2)$ possible $s$. A third count fixes both ratios and $k,k'$, leaving $O(C)$ choices of $l'$ by \eqref{narrow} and at most one $l$ by \eqref{inc}. With the factor $1/(ACUV)$ from multiplicities and normalization the remaining contribution is at most a constant times
\[
 \frac1{AC}\min\left\{\frac{H^4}{UV}+\frac{H^4CV}{AU},
                       \frac{H^4 U}{V},\ H^2 CUV\right\}
 \ll \frac{H^3}{A\sqrt C}+\frac{H^4}{A^{3/2}\sqrt C}.
\]
Here $\min(x+y,z,w)\le\sqrt{xw}+\sqrt{yz}$ for nonnegative entries. The two bounds on the right are $O(N^{-1/120+o(1)})$ and $O(N^{-1/20+o(1)})$. The term with $\Delta$ is $\ll N^{\omega+o(1)}H^4A/N$ and saves a power for $0<\omega<\xi/2$. Summing the dyadic heights and taking the two square roots proves the proposition.
\end{proof}

\section{Products of prime intervals}\label{input}
We first prove frequency estimates for one cell. Fix $0<\theta\le0.005$ and $0<\xi<1/12$. A prime variable is restricted to an interval in $[Y,2Y]$ with $Y\ge N^\theta/2$, and primes dividing $N$ are omitted. All primes used exceed $N^\theta$. Take four nonempty lists of these variables and form their products $a,b,c,d$ at scales $A,B,C,D$ satisfying \eqref{scales}. Assume the number of variables is bounded in terms of $\theta$, and that intervals in the same list are disjoint. We call a position in a list a slot. The coefficients $\alpha,\beta,\gamma,\delta$ count the choices of the four products separately. They are Dirichlet convolutions of prime indicators. We use constants depending on the fixed cutoffs throughout.

At scale $B$ let $g_B$ be the density obtained by replacing each prime in the list by the measure $\dd u/\log u$ on its interval and taking the product of the variables. Define $g_A,g_C,g_D$ similarly. For example, fixing the other variables with product $z$ gives the density $\one_{y/z\in I}/(z\log(y/z))$ in $y$ for the last interval $I$. Integration of the reciprocal measures of the other variables shows that both the supremum and total variation of $g_B$ are $O_\theta(1/T)$. The prime number theorem applied one variable at a time gives
\begin{equation}\label{pnt:cells}
 \sum_{b\in I}\beta(b)=\int_I g_B(y)\dd y+O_{\theta,M}(B T^{-M})
\end{equation}
for every fixed $M$ and every interval $I$. Each omitted prime in a given slot costs at most $O_\theta(BN^{-\theta})$, and there are $O(T)$ such primes.

Set $\nu=\min(\theta,\xi)/100$, $Q=N^\nu$. With $c_q$ denoting the Ramanujan sum, put
\begin{align}
 \Pi_Q(v)&=\sum_{q\le Q}\frac{\mu(q)}{\varphi(q)}c_q(v),
 &c_q(v)&=\sum_{h\bmod q}^{*}e(hv/q),\label{piq}\\
 \beta_0&=g_B\Pi_Q,\qquad \delta_0=g_D\Pi_Q,
 &\beta_*&=\beta-\beta_0,\qquad \delta_*=\delta-\delta_0 .\label{bstar}
\end{align}
In \eqref{bstar} the densities are sampled at integers. The star on a residue sum denotes the units. Since $c_q(v)=\sum_{s\mid(q,v)}s\mu(q/s)$, the model satisfies $\Pi_Q(v)\ll N^{o(1)}$ for $1\le v\ll N$. Indeed the harmonic sum of $q/\varphi(q)$ with weight $1/q$ costs at most a power of $T$, and there are at most $\tau(v)$ choices for $s$, where $\tau$ is the divisor function.

For a sequence $h$ write $\widehat h(t)=\sum_v h(v)e(-vt)$ on $\R/\Z$. Put
\begin{equation}\label{sinc}
 F(y)=\int_{-1/2}^{1/2}\widehat{\beta_*}(t)e(ty)\dd t,
 \qquad
 G(y)=\int_{-1/2}^{1/2}\widehat{\delta_*}(u)e(uy)\dd u .
\end{equation}
Thus $F(b)=\beta_*(b)$ and $G(d)=\delta_*(d)$ at integers. We have
\begin{equation}\label{size}
 \|F\|_\infty+\|F'\|_\infty+\|G\|_\infty+\|G'\|_\infty\ll N^{o(1)},\qquad
 \|F\|_2^2\ll BN^{o(1)},\quad \|G\|_2^2\ll DN^{o(1)} .
\end{equation}
Plancherel gives the last two estimates. For the others expand the finite sums and use
$\int_I t^j e(ty)\dd t\ll_j(1+|y|)^{-1}$ for $I\subset[-1/2,1/2]$ and $j=0,1$. Summing over the translates costs $O(\log N)$ uniformly in the real argument. In particular \eqref{size} holds after restricting the defining integrals to a bounded number of subintervals.

\subsection{The progression formula}
For any such interpolants define
\begin{equation}\label{cellform}
 \mathcal S(F,G)=\sum_{ab+cd=N}W(ab/N)\alpha(a)F(b)\gamma(c)G(d).
\end{equation}
Here one can also use sequences at the integer arguments. Every contributing pair satisfies $(a,c)=1$ since $(ac,N)=1$. For fixed $a,c$ apply Poisson summation to $b\equiv N\bar a\bmod c$ and set $x=ab$. This gives
\begin{equation}\label{pois}
 \mathcal S(F,G)=\sum_{k\in\Z}\K(k;F,G).
\end{equation}
All functions of $x$ in the compactly supported integrand are smooth. The multiplier on inserting the Fourier integrals at frequencies $t,u$ is
\begin{equation}\label{res}
 \frac N{ac}\,e\left(kN\frac{\bar a}c+\frac{Nu}c\right)
 \widehat W\left(\frac{N(k-ct+au)}{ac}\right).
\end{equation}
For any fixed $0<\omega<\xi$ we may restrict to
\begin{equation}\label{stripk}
 |k-ct+au|\le N^\omega ac/N
\end{equation}
with total error $O_J(N^{-J})$ for any fixed $J$. Indeed $\widehat W$ decays faster than any power, with each derivative of $W$ costing only a power of $T$. The Fourier $L^1$ norms in the integral are at most polynomial, and the tails in $k$ are summable. Thus $|k|\ll A+C$ suffices, even with bounded multipliers. The frequencies of the two interpolants and the integer progression frequency $k$ play different roles in \eqref{stripk}.

\subsection{Intervals and residue classes}
For the theorem below we allow a splitting of the prime variables in a product of scale $E$ into two nonempty groups at scales $E^y$ and $E^{1-y}$, up to constant factors. For any fixed integer $m\ge2$ set
\begin{equation}\label{split}
 \tau(y,m)=\min\left\{my,\frac{13m(1-y)}{15(m-1)}\right\}.
\end{equation}
At each scale $E=B,D,AB$ let $\tau_E=13/15$, or use an available value \eqref{split} if larger. One can use the actual logarithmic proportion $y$ of each cell. Only a fixed finite set of $m$ is used. The maximum of \eqref{split} over $y$ is $13m/(15m-2)\le13/14$.

\begin{theorem}[Prime products]\label{signed}
Let $F,G$ be given by \eqref{sinc}. With the analytic inputs of Section~\ref{density}, the following estimates hold with a fixed positive exponent margin $\epsilon$. In (i) and (ii) the interval may depend on $(a,c)$.
\begin{enumerate}[label=\textup{(\roman*)},itemsep=3pt]
\item For a fixed rational $\sigma\in(-1/2,1/2)$, the signed sum $\mathcal T_J(F,G)$ saves a power if
\begin{equation}
 J_{a,c}\subset\{k:|k+a\sigma|\le K\},\qquad (C+K)/A\le D^{\tau_D-1-\epsilon}.
\end{equation}
\item It also saves a power if $J_{a,c}$ lies within distance $K$ of either $(a+c)/2$ or $-(a+c)/2$ and $K/A\le D^{\tau_D-1-\epsilon}$.
\item In the full sum \eqref{pois}, the terms with $(k,ac)>1$ together save a power. One can also remove a smooth neighborhood of any fixed rational value of $k\bar c/a\bmod1$, of radius $N^{\tau_{AB}-1-\epsilon}$ for $0<\epsilon<1/1000$. Section~\ref{classes} specifies the smooth weights.
\end{enumerate}
\end{theorem}

For $m=2$ and $y=13/28$ the exponent in \eqref{split} is $13/14$. For example, if $A=N^{0.40}$ and $C=N^{0.35}$, such a split of $D$ gives a power saving for the signed sum on $|k|\le N^{0.352}$, since $0.40-0.65/14>0.352>0.35$. Section~\ref{cell} gives an example of a cell with this split and nonzero weight. The dependence of the two endpoints on $a,c$ in part~\textup{(ii)} is useful even when $A$ and $C$ are comparable.

\section{Small Fourier neighborhoods of long prime products}\label{density}
We use the following zero-free region from the Dirichlet nonvanishing theorem of \cite{zero}. For every Dirichlet character $\chi$ of any positive modulus,
\begin{equation}\label{zf}
 L(s,\chi)\ne0\qquad(\Re s>7/8),
\end{equation}
with the pole of a principal character at $s=1$ excluded. For the zeta function, Guth and Maynard combine their Theorem~1.2 with Ingham's estimate to obtain the exponent $30/13$ in \cite[(1.4)]{gm}. For Dirichlet characters we use \cite[Theorem~1.2]{cgl}, which also covers $q=1$. For the local partial fraction expansion and elementary zero count see \cite[\S\S12--16]{dav}. The integral estimate below is stated for fixed $q$. Its proof also records a uniform pointwise estimate. Remark~\ref{growing} discusses the dependence on $q$.

\begin{lemma}\label{packet}
Assume the zero-free and density estimates above.
Let $b$ be the convolution of the prime slots on one side of a cell, or any nonempty subcollection on that side. Let $E$ be the product of their scales and fix a reduced rational $\sigma=h/q$ independently of $N$. Put $d_*=30/13$.
For fixed $b_0>0$, $\epsilon>0$ and $N^{b_0}\le R\le E^{2/d_*-\epsilon}$, there is an $\eta>0$ such that
\begin{equation}\label{arcL}
 \int_{N^{b_0}/E\le |z|\le R/E} |\widehat b(\sigma+z)|^2\dd z
 \ll E N^{-\eta}.
\end{equation}
If $E$ splits into two subproducts of scales $E^{y+o(1)}$ and $E^{1-y+o(1)}$, the exponent $2/d_*$ can be replaced by $\min\{my,(2/d_*)m(1-y)/(m-1)\}$ for each fixed integer $m\ge2$.
\end{lemma}
\begin{proof}
All primes exceed $q$ for sufficiently large $N$. Expand $e(-hv/q)$ on the units in characters, with a constant depending on $q$. For $q=2$ this is constant on the support. For a given character, write
\begin{equation}
 P_i(s)=\sum_{\substack{p\in I_i\\p\nmid N}}\frac{\chi(p)}{p^{1+is}},
 \quad p\asymp Y_i,\qquad P(s)=\prod_iP_i(s),\qquad E=\prod_i Y_i .
\end{equation}
For fixed $q$ the character may be replaced by its primitive inducing character once $N$ is large enough. We prove the following moment bound, also for any nonempty subproduct with its corresponding $E$. For fixed $v\ge2$, $S=N^{b_0/2}$ and $S\le R_1\le \min(N^3,E^{v/d_*-\epsilon})$,
\begin{equation}\label{pmoment}
 \int_{S\le|s|\le R_1}|P(s)|^v\dd s\ll N^{-\eta}.
\end{equation}

Here are details for the explicit formula with sharp prime intervals. Smooth the indicator of $I_i$ at half-integer endpoints using a fixed mollifier of radius $1/4$ in the original variable, preserving every integer value. Call the resulting function $\phi_i$. Its total variation is bounded. For $f(x)=\phi_i(x)x^{-1-is}/\log x$ and $-1/2\le u\le2$ the Mellin transform satisfies
\begin{equation}
 |\widetilde f(u+it)|\ll_j
 Y_i^{u-1}\min\{(1+|t-s|)^{-1},Y_i^j(1+|t-s|)^{-j}\}.
\end{equation}
This follows by integration by parts in $\log x$. Integrate $-(L'/L)(w,\chi)\widetilde f(w)$ on $\Re w=2$ and move to $-1/2$. The standard local partial fraction formula and the zero count in a unit interval give horizontal contours tending to infinity with logarithmic derivative $O_q(\log^2(2+|\Im w|))$ there. One can choose heights at distance $\gg_q1/\log(2+|\Im w|)$ from all ordinates in each such interval. The left line costs $O_q(Y_i^{-3/2} T^{O(1)})$ by the functional equation. Any residue at zero costs $O_q(1/Y_i)$. Writing $\chi_0$ for the principal character, the pole in that case, nontrivial zeros $\beta+i\gamma$, prime powers, and excluded primes give, for $|s|\le N^3$,
\begin{equation}\label{expl}
 |P_i(s)|\ll_q T^{O(1)}
 \left(\one_{\chi=\chi_0}(1+|s|)^{-1}+Y_i^{-1/2}
 +\sum_{|\gamma|\le2N^8}\frac{Y_i^{\beta-1}}{1+|s-\gamma|}\right).
\end{equation}
The higher derivative bound absorbs the omitted tail. Prime powers cost $O(Y_i^{-1/2}T^2)$ and primes dividing $N$ cost $O(T/Y_i)$.

Set $w_i=\log Y_i/\log E$. Weighted arithmetic--geometric mean gives
$|P(s)|^v\le\sum_i w_i|P_i(s)|^{v/w_i}$. All $w_i$ are bounded below in terms of $\theta$ for the products used here. The sum of $(1+|s-\gamma|)^{-1}$ is $O(T^2)$ in \eqref{expl}. Weighted convexity thus yields
\begin{equation}\label{densitypoint}
 |P(s)|^v\ll T^{O_{\theta,v}(1)}
 \left(\one_{\chi=\chi_0}(1+|s|)^{-v}+E^{-v/2}
 +\sum_{|\gamma|\le2N^8}\frac{E^{-v(1-\beta)}}{1+|s-\gamma|}\right).
\end{equation}
Only the principal $L$-function contributes a pole. Each factor uses the same character, so the argument needs no hypothesis on correlations between zeros.

We record the uniformity of \eqref{densitypoint} separately from the fixed-modulus integral estimate. It holds for all $q\le N$ when $P_i$ is defined with the character modulo $q$ itself. The local zero count and contour bounds for the primitive character involve powers of $\log(q(2+|\Im w|))$. Up to height $2N^8$ this costs powers of $T$, and in the tail the same logarithms are absorbed by the higher derivative estimate. On passing back from the inducing character, deleting primes dividing $q$ costs $O(T/Y_i)$ in each sum. The additional Euler factors have no zeros in $\Re w>0$, so all zeros in the open strip are counted for the character modulo $q$. This gives the asserted uniformity for a bounded number of slots.

The first two terms integrate to $\ll S^{1-v}+R_1E^{-v/2}$. Zeros with $\beta<1/2$ satisfy the same bound as the second term up to logarithms. For the remaining zeros put $d=1-\beta\in[1/8,1/2]$ by \eqref{zf} and partition into intervals of width $1/T$. At height up to $Y$ the count in such a strip is
$\ll N^{o(1)}Y^{\min(1,d_*d)}$ by \cite{gm,cgl} and the elementary zero count. In detail, \cite[Theorem 1.2]{cgl} gives
\begin{equation}\label{cgl}
 \sum_{\chi\bmod q}N(1-d,Y,\chi)\le(qY)^{o(1)}
 \left(q^{7d/3}Y^{2d}+(qY)^{30d/13}\right)
\end{equation}
for $1/2<1-d<1$, where $N(\sigma,Y,\chi)$ counts zeros with real part at least $\sigma$ and ordinate in $[-Y,Y]$. Thus the exponent of $Y$ for fixed $q$ is $30d/13$. One can take the arbitrarily small exponent losses uniformly by monotonicity on a sufficiently fine fixed grid, using the elementary estimate near $1/2$. Up to height $2R_1$ each kernel integrates to $O(T)$. On a dyadic band of height $Y>2R_1$ it integrates to $O(R_1/Y)$. Since the exponent of $Y$ is at most one, either case costs at most
\begin{equation}
 N^{o(1)} E^{-vd} R_1^{\min(1,d_*d)}
 \le N^{o(1)} E^{-\epsilon d_*d}.
\end{equation}
This is a power saving, proving \eqref{pmoment}.

For the improved range write $P=P'P''$ as in the lemma. By the mean value bound for the Dirichlet polynomial $(P')^m$,
\begin{equation}
 \int_{|s|\le R_1}|P'(s)|^{2m}\dd s
 \ll N^{o(1)}(1+R_1 E^{-my+o(1)}).
\end{equation}
Indeed the coefficients at scale $Y=E^{my+o(1)}$ are $\ll N^{o(1)}/Y$ and the off-diagonal integrals are $\ll Y/|j-j'|$. Apply \eqref{pmoment} to $P''$ with $v=2m/(m-1)$, then use Hölder. With the stated strict margins the full second moment saves a power.

Finally take a fixed smooth $\psi_0$ of compact support in $(0,\infty)$ equal to one on the scaled product support. For $z=v_0/E$, Mellin inversion gives the character-twisted sum at offset $z$ as
\begin{equation}\label{mellin}
 \frac{E}{2\pi}\int_\R E^{is}P(s)
 \left(\int_0^\infty \psi_0(y)y^{is} e(-v_0y)\dd y\right)\dd s .
\end{equation}
For $N^{b_0}\le |v_0|\le R$ the part outside $S\le |s|\le C_0R$ is negligible by repeated integration by parts, taking $C_0$ large. On the retained range apply Plancherel first in $v_0$ and then in $\log y$. After $\dd z=\dd v_0/E$ the result is $\ll E\int_{S\le|s|\le C_0R}|P(s)|^2\dd s$ plus negligible tails. Absorbing $C_0$ in the fixed margin proves \eqref{arcL}.
\end{proof}

\subsection{Centering at rational frequencies}\label{trimsection}
Let $\Sigma$ be the reduced residue classes modulo one with denominators in a fixed finite set containing $1,2$. All numerators at these denominators are included. Fix $0<\epsilon_0<1/1000$ and put
\begin{equation}\label{radii}
 \rho_B=B^{\tau_B-1-\epsilon_0},\qquad
 \rho_D=D^{\tau_D-1-\epsilon_0},\qquad
 \rho=N^{\tau_{AB}-1-\epsilon_0}.
\end{equation}
Write $F^\circ,G^\circ$ for the interpolants in \eqref{sinc} with the intervals $\|t-\sigma\|\le\rho_B$, $\|u-\sigma\|\le\rho_D$, respectively, deleted for every $\sigma\in\Sigma$. These functions satisfy \eqref{size}. For parts \textup{(i)} and \textup{(ii)} take $\epsilon_0<\epsilon$. For part \textup{(iii)} take $\epsilon_0=\epsilon$.

\begin{lemma}\label{trimlemma}
For some $\eta>0$,
\begin{equation}\label{normtrim}
 \|F-F^\circ\|_2^2\ll B N^{-\eta},\qquad
 \|G-G^\circ\|_2^2\ll D N^{-\eta}.
\end{equation}
Consequently
\begin{equation}\label{trim}
 \mathcal T_J(F,G)=\mathcal T_J(F^\circ,G^\circ)+O(N^{1-\eta'})
\end{equation}
for some $\eta'>0$, including the full sum in \eqref{pois}.
\end{lemma}
\begin{proof}
We work at scale $D$ about $\sigma=h/q\in\Sigma$. Where $Q/D\le|z|\le\rho_D$ modulo one, use Lemma~\ref{packet} with $b_0=\nu/2$ for $\widehat\delta(\sigma+z)$. For the model $g_D\Pi_Q$, summation by parts bounds the matching rational by $O(1/|z|)$ and all other terms together by $O(Q^3)$. Indeed the sum of absolute coefficients in \eqref{piq} is at most $Q$, distinct fractions are separated by $Q^{-2}$, and $\rho_D=o(Q^{-2})$. This costs $O(D/Q+Q^6)$ in squared norm.

On the innermost interval $|z|\le Q/D$ the model cancels the principal component of the prime product. The precise estimate is
\begin{equation}\label{tiny}
 \widehat\delta(h/q+z)
 =\frac{\mu(q)}{\vp(q)}\int g_D(y)e(-zy)\dd y+
 O\left(D Q^{3/2}N^{-\theta/10}T^{O(1)}\right).
\end{equation}
Expand $e(-hv/q)$ on units modulo $q$ in multiplicative characters. The principal coefficient is $\mu(q)/\vp(q)$ and the sum of absolute coefficients is at most $\sqrt q$. For each prime interval of scale $Y_i$ the explicit formula used in \eqref{expl}, at $s=0$ with the principal pole retained, gives
\begin{equation}
 \sum_{p\in I_i,\ p\nmid N}\chi(p)
 =\one_{\chi\ {\rm principal}}\int_{I_i}\frac{\dd t}{\log t}
  +O(Y_i^{7/8}T^{O(1)}).
\end{equation}
Indeed the pole gives the integral up to bounded endpoint errors. The zeros contribute $O(Y_i^{7/8}T^{O(1)})$ by the local count and \eqref{zf}. Partial summation on the interval inserts the factor $p$. Apply the estimate to one slot for a nonprincipal character, and successively to every slot in the principal term. The additive twist has variation $O(1+Q)$ at each step. This proves \eqref{tiny}, with room in the exponent. For the model, Euler summation at the matching frequency costs $O(1+Q)$ and the other frequencies again cost $O(Q^3)$. Integrating the squared error over a length $2Q/D$ saves a power by the definition of $\nu$. Sum over the centers. The other scale is identical. Equation \eqref{trim} follows from Theorem~\ref{sample}, \eqref{scales} and \eqref{size}. For the full sum first truncate by \eqref{stripk}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{signed}\textup{(i)--(ii)}]
Include the center in question and its denominator in $\Sigma$. On the strip \eqref{stripk}, $|k+a\sigma|\le K$ forces
\begin{equation}
 a|u-\sigma|\le c/2+K+N^\omega ac/N .
\end{equation}
This places $u$ in a deleted interval if $\epsilon_0<\epsilon$. At the positive endpoint we have
\begin{equation}
 c(1/2-t)+a(1/2+u)=(a+c)/2-k+O(N^\omega ac/N).
\end{equation}
Both terms on the left are nonnegative. Hence $|u+1/2|\le K/a+O(N^\omega c/N)$ independently of the relative sizes of $A,C$. Reflect both signs at the other endpoint. The trimmed contribution is negligible in each case, so \eqref{trim} proves the two assertions.
\end{proof}

\section{Summing residue classes exactly}\label{classes}
First take $f=F^\circ$ and $g=G^\circ$. We return to the original interpolants at the end of the section. For a smooth function $M$ on $\R/\Z$ write
\begin{equation}
 M(t)=\sum_{\ell\in\Z}m_\ell e(\ell t).
\end{equation}
We use $M=1$ or a periodized $\chi((t-\sigma)/\rho)$, where $\sigma\in\Sigma$, $0\le\chi\le1$ is smooth, supported in $[-2,2]$ and equal to one on $[-1,1]$. With $\rho$ as in \eqref{radii}, the latter choice satisfies
\begin{equation}\label{ml}
 |m_\ell|\ll_j \rho(1+\rho|\ell|)^{-j},\qquad
 \sum_\ell |m_\ell|\ll1,\qquad
 \sum_\ell |\ell m_\ell|\ll1/\rho .
\end{equation}
For $M=1$ only $m_0=1$ is present. Write $\mathcal R(M)$ for the full \eqref{object} summed over all $k$ with $b_{a,c,k}=M(k\bar c/a)$. Let $\mathcal R_{\pr}(M)$ also impose $(k,ac)=1$. For these smooth Fourier series the shifts $|\ell|>N^{1/4}$ have negligible total cost by \eqref{ml}. Such a truncation is legitimate already in \eqref{object} by \eqref{res}.

\subsection{Divisibility and a shifted sampling identity}
Choose any subset of the prime slots of $a$ and of $c$, and denote their products by $d,e_0$ respectively, allowing the empty product $1$. Write $a=da_0$, $c=e_0c_0$. On the contributing coprime pairs, imposing $de_0\mid k$ gives $k=de_0 h$ and
\begin{equation}
 k\ph_{a,c}(x)\equiv h\ph_{a_0,c_0}(x),\qquad
 k\bar c/a\equiv h\overline{c_0}/a_0 \pmod1.
\end{equation}
Use the convention that a fraction modulo one with denominator one is zero modulo one. For a Fourier term of $M$ the total phase becomes
\begin{equation}\label{recipM}
 h\left((N-\ell)\overline{a_0}/c_0-\frac{x-\ell}{a_0c_0}\right)\pmod1 .
\end{equation}
Summing over $h$ by Poisson therefore gives, for this pair and shift, apart from $m_\ell$ and the short coefficients,
\begin{equation}\label{shift}
 \frac{1}{de_0}\sum_{\substack{n\in\Ip\\a_0\mid n-\ell,\ c_0\mid N-n}}
 W(n/N)\,f(n/(da_0))g((N-n)/(e_0c_0)).
\end{equation}
The factor $a_0c_0$ from the comb cancels that part of the denominator. The target in the second divisibility condition is still $N$. No estimate averaged over nearby targets is involved.

We now extend the right hand side to all pairs of slots, dropping the original coprimality. This costs $O(N^{1-\theta+o(1)})$ uniformly per retained shift. Indeed $n-\ell,N-n>0$ and summing over $a_0,c_0$ costs $N^{o(1)}$ by the divisor bound. The reciprocal masses of the selected products are bounded by $N^{o(1)}$. If $a_0,c_0$ share a prime $s>N^\theta$, then $s\mid N-\ell$ and $n\equiv N\bmod s$. The number of such $n$ is $O(N^{1-\theta+o(1)})$. If $d$ shares a prime $s$ with $c_0$, sum over $s\mid N-n$ and use the cost $\ll N^{o(1)}/s$ in the reciprocal $d$ sum. The same argument applies to $e_0,a_0$. If $d,e_0$ share a prime use $\sum_{s>N^\theta}s^{-2}\ll N^{-\theta}$. This proves the assertion by \eqref{size}.

\subsection{Dilation estimate and primitive frequencies}
We state the range of the argument so that it can also be applied to sharp interval restrictions.

\begin{proposition}[Primitive restriction]\label{primitiveBV}
Use the zero-free half-plane \eqref{zf}.
Take the short prime products and scales of Section~\ref{input}, allowing the two sides to be written in either order. Suppose $f,g$ have Fourier support in $[-1/2,1/2]$, supremum bounds $N^{o(1)}$ and squared $L^2$ norms $\ll BN^{o(1)},DN^{o(1)}$ respectively. Assume their transforms vanish for $|t|<Q/B$ and $|t|<Q/D$, respectively. For any common function $M$ on the circle with bounded supremum and bounded variation, uniformly for fixed bounds,
\begin{equation}\label{prim}
 \mathcal R_{\pr}(M)=\mathcal R(M)+O(N^{1-\eta}).
\end{equation}
\end{proposition}
\begin{proof}
For a selection $d,e_0$ from the preceding subsection use the exact finite expansion
\begin{equation}\label{dftexact}
 M(h\overline{c_0}/a_0)=\sum_{|\ell|\le a_0/2}
 D_{a_0,M}(\ell)e(\ell h\overline{c_0}/a_0),\quad
 D_{a_0,M}(\ell)=\frac{1}{a_0}\sum_{j\bmod a_0}M(j/a_0)e(-j\ell/a_0).
\end{equation}
Since $a_0$ is odd this uses one representative of each class, also for $a_0=1$. Finite summation by parts gives $|D_{a_0,M}(\ell)|\ll (1+|\ell|)^{-1}$. Each shift gives \eqref{shift} with $m_\ell$ replaced by $D_{a_0,M}(\ell)$. The proof of the coprimality extension only needs $|\ell|\ll A=o(N/L)$ and now costs an extra logarithm. The coefficient and the cutoff $2|\ell|\le a_0$ depend only on $a_0$ and $\ell$.

For a nonempty choice of slots of $a$, let $\alpha_d$ be their product sequence at scale $P$. Define
\begin{equation}
 R_f(y)=\sum_d\frac{\alpha_d(d)}d f(y/d).
\end{equation}
We need a uniform sampled estimate for this function. With $a_0$ in the complementary support and $Y=N/a_0\asymp PB$ up to factors $O(L)$,
\begin{equation}\label{smallR}
 \int_{Y/(2L)}^{2Y}|R_f(y)|^2\dd y\ll Y N^{-\eta},\qquad
 \sum_{\substack{j\in\Z\\ j+z\in[Y/L,Y]}} |R_f(j+z)|^2\ll Y N^{-\eta'}
 \quad(z\in\R).
\end{equation}
Here and below positive savings may decrease from line to line.

For the first assertion, multiply $f(By)$ by a compact smooth cutoff equal to one on the required range of $y$ and supported in $[1/(C_1L),C_1L]$, enlarging $C_1$ as necessary. In logarithmic coordinates the two Mellin factors are
\begin{equation}
 \sum_d\alpha_d(d)d^{-1-is},\qquad
 \int_0^\infty f(By)\Psi(y)y^{-is}\frac{\dd y}{y}.
\end{equation}
The second has squared norm $\ll N^{o(1)}$ by the assumed $L^2$ bound and the cutoff. For $|s|\le Q^{1/2}$ it is negligible to any power by integrating the Fourier representation by parts, since $B|t|\ge Q$ on its support. The $L^1$ norm of $\widehat f$ is $\ll \sqrt B N^{o(1)}$. For $|s|>N^3$ repeated Mellin integration by parts gives an arbitrarily small $L^2$ tail. In between, the first factor is a product of prime sums. By \eqref{expl} and the zero-free bound, one slot at scale $Y_i$ costs
$\ll N^{o(1)}(Q^{-1/2}+Y_i^{-1/8})$, and the others cost $N^{o(1)}$. As $Y_i\ge N^\theta$ up to constants, Mellin Plancherel gives the first estimate. For the second, $R_f$ has Fourier support in $[-1/2,1/2]$. Reproduce it by convolution with a Schwartz kernel whose transform is one on this interval. Cauchy--Schwarz and the uniformly bounded sum of absolute translates of the kernel give the local sampling bound from the enlarged integral, with negligible distant tail by $\|R_f\|_\infty\ll N^{o(1)}$.

For fixed $\ell$, after the preceding coprimality extension the first factor in \eqref{shift}, summed with its coefficients, is
\begin{equation}
 U_\ell(n)=\sum_{a_0\mid n-\ell}\alpha_0(a_0)R_f(n/a_0)
\end{equation}
with $\alpha_0$ the complementary product. By Cauchy--Schwarz over the divisors and \eqref{smallR} at $z=\ell/a_0$,
\begin{equation}\label{U}
 \sum_{n\in\Ip}|U_\ell(n)|^2
 \ll N^{o(1)}\sum_{a_0\asymp A/P}\frac{N}{a_0}N^{-\eta'}
 \ll N^{1-\eta'+o(1)} .
\end{equation}
The second side has the same bound for nonempty slots of $c$ and a trivial $N^{1+o(1)}$ bound otherwise. The argument is symmetric when only the second selection is nonempty. Insert $D_{a_0,M}(\ell)$ and its range restriction into $\alpha_0(a_0)$ in \eqref{U}, after extracting the bound $O((1+|\ell|)^{-1})$. Cauchy--Schwarz in $n$ and summation over shifts cost only a logarithm. In each nonempty term of inclusion--exclusion at least one side saves a power. This gives \eqref{prim}.
\end{proof}
In particular $F^\circ,G^\circ$ satisfy the hypotheses. The conclusion concerns the aggregate over frequencies and short pairs.

\subsection{A smooth restriction on the inverse residue}\label{inv}
Take $M$ to be one of the periodized bumps. For the empty selection $d=e_0=1$, formula \eqref{shift} gives, initially with $|\ell|\le N^{1/4}$,
\begin{equation}\label{project}
 \mathcal R(M)=\sum_{n\in\Ip}W(n/N)
 \left(\sum_\ell m_\ell \sum_{a\mid n-\ell}\alpha(a)f(n/a)\right)
 \sum_{c\mid N-n}\gamma(c)g((N-n)/c)+O(N^{1-\eta}).
\end{equation}
The first argument $n/a$ can be replaced by $(n-\ell)/a$ with total error
$\ll N^{1+o(1)}/(A\rho)$, a power saving by the choice of $\rho$. Indeed $\|f'\|_\infty\ll N^{o(1)}$ by Section~\ref{input}, so \eqref{ml} and the divisor bound apply. We can extend the resulting convolution over all $\ell$ by rapid decay, interpreting it as a sum over $a$ dividing the integer in question, with the finite support of $\alpha$ used also at zero.

Set $V_f(n)=\sum_{a\mid n}\alpha(a)f(n/a)$ for $n\in\Z$. The transform of the first parenthesis after replacement is
\begin{equation}\label{fullproj}
 M(-\lambda)\widehat V_f(\lambda),\qquad
 \widehat V_f(\lambda)=\sum_a\alpha(a)\widehat f_{\rm per}(a\lambda),
\end{equation}
where the subscript means periodic extension of the unit interval transform. We show
\begin{equation}\label{energysmall}
 \int_{\|\lambda+\sigma\|\le2\rho}|\widehat V_f(\lambda)|^2\dd\lambda
 \ll N^{1-\eta}.
\end{equation}
Throughout, $\lambda$ ranges over one period. Since every $a$ is coprime to the fixed denominator $q$ of $\sigma$, the transform vanishes for $\|\lambda+\sigma\|\le Q/(C_2N)$ with a sufficiently large constant $C_2$, by \eqref{radii}. Indeed $\rho_B\gg Q/B$ and $\Sigma$ contains every reduced numerator at denominator $q$.

On the remaining annulus replace $f$ by the raw sequence $\beta$ minus its model $g_B\Pi_Q$. The discarded part $h$ satisfies $\|h\|_{\ell^2(\Z)}^2\ll B N^{-\eta}$ by \eqref{normtrim} and Parseval. Its dilation sum has squared norm $\ll N^{1-\eta'}$. For $0<|n|\le N^{12}$ this follows from the divisor bound as in \eqref{U}, and for $n=0$ the cost is $\ll A^2N^{o(1)}$ by the supremum bound. For the farther tail, the cut transforms are piecewise smooth with total variation $O(N^4)$, by counting their endpoints and differentiating the finite trigonometric polynomials. Hence $|h(j)|\ll N^4/|j|$ and the tail contributes $\ll N^{8}A^4/N^{12}$. This also justifies the $\ell^2$ transforms in \eqref{fullproj}.

The raw product $\alpha*\beta$ is a convolution of prime slots of total scale $AB$ between constant multiples of $N/L$ and $N$. Apply Lemma~\ref{packet} at $-\sigma$ with $b_0=\nu/2$, using a slightly smaller margin at the upper endpoint. This proves the required estimate for its transform.

For clarity we give the details for the model, where many rational peaks can coincide. In a lift of the interval about $-\sigma$, summation by parts bounds its transform in absolute value by
\begin{equation}\label{model}
 \ll N^{o(1)} B\sum_{a\asymp A}\sum_{j\le Q}
 \sum_{\substack{l\in\Z,\ (l,j)=1\\ |l+aj\sigma|\ll j(1+A\rho)}}
 \frac{1}{1+N|\lambda-l/(aj)|}.
\end{equation}
The $a$-sum here retains $(a,q)=1$. Each residue class modulo $j$ is represented by a nearest lift to $aj\lambda$. We have only enlarged the sum, and $aB\gg N/L$ accounts for a logarithmic factor. At the exact center $l/(aj)=-\sigma$, the reduced fraction $l/j=-a\sigma$ forces $j=q$. Its contribution to the squared integral outside the deleted center is $\ll N^{1+o(1)}/Q$.

For other centers $\zeta=l/(aj)$ let $m(\zeta)$ be their multiplicity. A reduced denominator $b$ forces $b\mid a'j'$ in every other representation. For each $j'\le Q$ there are $\ll A j'/b$ admissible $a'$ (zero if the required step is too large). Since $b=aj/(l,aj)$, this gives
\begin{equation}
 m(\zeta)\ll Q^2(l,aj).
\end{equation}
To sharpen this, use $\sum_{j'\le Q}(b,j')\le Q\tau(b)$, hence $m(\zeta)\ll N^{o(1)}Q(l,aj)$. Put $i=ql+q\sigma aj$, a nonzero integer. Then $(l,aj)\le(i,aj)$ and $|i|\ll_q j A\rho$, since $A\rho\gg1$. Summing $(i,aj)$ by divisors gives
\begin{equation}
 \sum_\zeta m(\zeta)^2\ll N^{o(1)} Q
 \sum_{a\asymp A}\sum_{j\le Q}j A\rho
 \ll N^{o(1)}Q^3 A^2\rho .
\end{equation}
Distinct peaks are spaced by $\gg(AQ)^{-2}\gg1/N$. The sum of the kernels $(1+N|\lambda-\zeta|)^{-1}$ over distinct centers is $O(\log N)$. Cauchy--Schwarz with those kernels and integration of \eqref{model} bound the off-center squared integral by
\begin{equation}
 \ll N^{o(1)}(B^2/N) Q^3 A^2\rho\ll N^{1+o(1)} Q^3\rho .
\end{equation}
This saves a power and proves \eqref{energysmall}. Apply Plancherel to \eqref{fullproj} and Cauchy--Schwarz to \eqref{project}, using the divisor bound on the second factor. We obtain $\mathcal R(M)\ll N^{1-\eta}$. This proves the estimate for a single bump. By \eqref{prim} it also holds with the primitive restriction.

\subsection{Restoring the original interpolants and isolating zero}
To pass to the original functions, replace the factors in \eqref{shift} one at a time. For $h=F-F^\circ$ and any choice of slots, including the empty one, Minkowski's inequality gives
\begin{equation}
 \|R_h\|_2\le\sum_{d\asymp P}|\alpha_d(d)|d^{-1/2}\|h\|_2
 \ll\sqrt P\,\|h\|_2 .
\end{equation}
Here $P=1$ and $R_h=h$ for the empty choice. By the support of its Fourier transform, $\sum_{j\in\Z}|R_h(j+z)|^2=\|R_h\|_2^2$ for every $z$. Hence the left side of \eqref{U} with $h$ in place of $f$ is bounded by
\begin{equation}
 N^{o(1)}(A/P)P\|h\|_2^2\ll AB N^{-\eta+o(1)}
\end{equation}
by \eqref{normtrim}. The cost of extending the coprimality remains valid by \eqref{size}. The same proof applies to the second factor, while either unchanged side admits the trivial bound in \eqref{U} with exponent $1+o(1)$. Cauchy--Schwarz and \eqref{ml} now prove Theorem~\ref{signed}\textup{(iii)} for the original functions.

We also have $\K(0;F,G)\ll N^{1-\eta}$ for some $\eta>0$. First apply \eqref{trim} with $J_{a,c}=\{0\}$. In \eqref{object} the coprimality can then be dropped at cost $O(N^{1-\theta+o(1)})$ by summing $s^{-2}$ over shared primes $s>N^\theta$. The resulting integrand is $W(x/N)R_{F^\circ}(x)R_{G^\circ}(N-x)$, where all short slots are selected on each side. The integral bound of \eqref{smallR} for $a_0=c_0=1$ and Cauchy--Schwarz give the assertion.

\section{Combining the frequency estimates}\label{joint}
Choose a real even profile $\chi$ as in Section~\ref{classes}. Put
\begin{equation}\label{maskdef}
 M_*(t)=1-\sum_{\sigma\in\Sigma}\sum_{j\in\Z}\chi((t-\sigma-j)/\rho).
\end{equation}
The supports are disjoint for large $N$, so $0\le M_*\le1$. By linearity both sum bounds in \eqref{ml} hold for $M_*$, with its constant term included. The use of a full set of numerators at each chosen denominator makes $M_*$ even. The index $j$ in this display runs over translates and is independent of the index used for cells.

\begin{theorem}[Sparse modes with a common residue weight]\label{BVsave}
Take the short prime products of Section~\ref{input}, with scales as in \eqref{scales} after ordering the short scales. In the multiplier either orientation may be used. Let $F,G$ be bounded by $N^{o(1)}$ and take
\[
 b_{a,c,k}=M(k\bar c/a)\quad\hbox{or}\quad
 b_{a,c,k}=\one_{(k,ac)=1}M(k\bar c/a)
\]
for any common function of bounded supremum and bounded variation on the circle. Each of the following choices of a set $\HH$ gives
\begin{equation}\label{bvset}
 \sum_{k\in\HH}|\K_b(k;F,G)|\ll N^{1-\eta}.
\end{equation}
\begin{enumerate}[label=\textup{(\roman*)},nosep]
\item All modes $1\le |k|\le N^\kappa$ for fixed $0<\kappa<1/132$.
\item Any set of at most $N^{1/156}$ nonzero integers of polynomial size.
\end{enumerate}
The saving is uniform for fixed bounds on the supremum and variation.
\end{theorem}
\begin{proof}
Write $p=\log_N\max(A,C)$, $r=\log_N\min(A,C)$ and $g=1-p-r$. For the fourth moment the sides can be reordered by $x\mapsto N-x$ and $k\mapsto-k$, carrying the multiplier along. The following trilinear argument keeps the orientation of the inverse residue.

\paragraph{The trilinear estimate with the multiplier.}
We record explicitly the dependence on $K$ for $|k|\asymp K$, where $K\ge1$. Theorem~1 and Remark~1 of Bettin and Chandee \cite{bc} give for three coefficient vectors supported at scales $U,V,Y$ the estimate
\begin{align}
 &\left|\sum_{\substack{u,v,h\\(u,v)=1}}x_u y_v z_h
 e\left(\vartheta h\frac{\bar u}v+f_h(u,v)\right)\right|
 \ll_\eps N^\eps\|x\|_2\|y\|_2\|z\|_2
 \left(1+\frac{|\vartheta|Y+X}{UV}\right)^{1/2}\nonumber\\[-2pt]
 &\hspace{38mm}\times\left[(YUV)^{7/20}(U+V)^{1/4}
          +(YUV)^{3/8}\big(Y(U+V)\big)^{1/8}\right].\label{bc}
\end{align}
Here the scales are polynomially bounded, $\vartheta$ is a nonzero integer, $h>0$, $X>1$, and the real $C^1$ functions $f_h$ satisfy $|\partial_u f_h|\ll X/(u^2v)$, $|\partial_v f_h|\ll X/(uv^2)$ on the support. We split the signs of the original frequency and use dyadic intervals, taking coefficients zero outside the indicated set.

For a dyadic band $|k|\asymp K$ containing $H$ of the selected modes, choose scalar phases aligning the integrated coefficients. Impose primitivity by inclusion--exclusion in the short prime slots, or keep only the empty selection if primitivity is absent. For each selection $d,e_0$ use the finite expansion \eqref{dftexact}. At fixed $\ell$ place its coefficient and cutoff in the $a_0$ vector, extracting $O((1+|\ell|)^{-1})$. The resulting phase is \eqref{recipM}. The original coprimality is retained by taking $(d,e_0)=1$ and imposing $(a_0,e_0)=(c_0,d)=1$ in the individual sequences. The condition $(a_0,c_0)=1$ enters \eqref{bc}. Put
\begin{equation}
 A'=A/d,\qquad C'=C/e_0,\qquad K'=K/(de_0).
\end{equation}
Empty ranges are omitted. The prefactor in \eqref{object} is $1/(de_0)$ in addition to $1/(a_0c_0)$. For $|\ell|\ll A$ the parameter in \eqref{bc} is $\pm(N-\ell)$ and the perturbation is $\mp h(x-\ell)/(a_0c_0)$ with $h>0$. Thus $X\ll K'N$ suffices. At fixed $x$ the short-index norms, including $1/a_0$ and $1/c_0$, are $\ll N^{o(1)}/\sqrt{A'}$ and $\ll N^{o(1)}/\sqrt{C'}$ by the supremum bounds. The third norm is $\ll\sqrt H$, because $h$ is restricted by $de_0h\in\HH$ up to sign. Integration in $x$, followed by division by $N$, gives
\begin{equation}
 \ll_\eps \frac{N^\eps}{de_0}\sqrt{\frac{H}{K'}}
 \left(1+\frac{K'N}{A'C'}\right)^{1/2}
 \left[(K')^{17/20}(A'C')^{-3/20}(A'+C')^{1/4}
 +K'(A'C')^{-1/8}(A'+C')^{1/8}\right].
\end{equation}
The ratio $K'N/(A'C')=KN/(AC)$ is unchanged. After including the factor $(K/K')^{1/2}$, the two bracketed terms decrease by factors at least $(de_0)^{1/5}$ and $(de_0)^{3/8}$ respectively, since $A'+C'\le A+C$. The reciprocal masses in $d,e_0$ are bounded and the shift majorants cost $O(T)$. Thus the normalized sum on this band is
\begin{equation}\label{bcband}
 \ll_\eps N^\eps\sqrt{\frac{H}{K}}\left(1+\frac{KN}{AC}\right)^{1/2}
 \left[K^{17/20}(AC)^{-3/20}(A+C)^{1/4}
 +K(AC)^{-1/8}(A+C)^{1/8}\right].
\end{equation}
\paragraph{The low modes.}
Use $H\ll K$ in \eqref{bcband}. For $K\le N^\kappa$, \eqref{bcband} saves a power if
\begin{equation}\label{bccond}
 27\kappa<8p+13r-10,\qquad 12\kappa<4p+5r-4
\end{equation}
with a fixed margin. If $g\ge1/44$, apply \eqref{crit}, using $p\ge1/3-o(1)$ and $r\ge1/10-o(1)$. If $g<1/44$, we have
\begin{align}
 8p+13r-10&\ge\tfrac12-13g>9/44=27/132,\\
 4p+5r-4&\ge\tfrac12-5g>17/44>12/132
\end{align}
since $p\le1/2$. Summing over the bands proves part~\textup{(i)}.

\paragraph{An arbitrary sparse set.}
Put $s=1/156$ and $t=\log_N K$. If $t\ge4s-g+\xi/10$, apply \eqref{bandest}. The two exponents from its last term are at most $4s-g-t\le-\xi/10$ and $4s-g-r< -0.07$ for large $N$. The other terms save a power by \eqref{scales}.

If $t<4s-g+\xi/10$, use $H\le N^s$ in \eqref{bcband}. The sufficient inequalities become
\begin{align}
 17t+10s&<8p+13r-10,\qquad
 8t+4s<4p+5r-4 .\label{blend}
\end{align}
Indeed the two exponents in \eqref{bcband}, up to $\eps$, are the differences in \eqref{blend} divided by $20$ and $8$, respectively. The first left side is at most $78s-17g+17\xi/10$, whereas the right side is at least $1/2-13g+5\xi-o(1)$. Since $78s=1/2$, there is a fixed margin. The second left side is at most $36s-8g+4\xi/5$ and the right side is at least $1/2-5g+\xi-o(1)$. This proves part~\textup{(ii)} by summing $O(T)$ bands.
\end{proof}

\paragraph{Larger exponents for fixed $\xi$.}
Fix $0<\xi<1/12$ and retain the respective hypotheses of Theorem~\ref{BVsave} and Proposition~\ref{unequal}. In parts \textup{(i)} and \textup{(ii)} of the theorem we may take the low frequency cutoff $N^{\kappa_\xi}$ and the cardinality bound $N^{s_\xi}$, respectively, where
\[
 \kappa_\xi=\frac1{132}+\frac{\xi}{20},\qquad
 s_\xi=\frac1{156}+\frac{\xi}{8}.
\]
Indeed, with $p,r,g$ as above, \eqref{scales} gives $p\le 1/2-\xi+o(1)$ and $g\ge2\xi-o(1)$. For the low modes use \eqref{crit} if $g\ge3\kappa_\xi+\xi/10$. Otherwise the right sides of \eqref{bccond} exceed the left sides by at least $2\xi/5-o(1)$ and $13/44-17\xi/20-o(1)$, respectively.

For the sparse set put $s=s_\xi$ and $t=\log_N K$. If $t\ge4s-g+\xi/10$, the last term in \eqref{bandest} has exponents bounded by $-\xi/10$ and $1/39-1/10-3\xi/2+o(1)$. The other terms save powers since $s<1/50$, $p\ge1/3-o(1)$ and $r\ge1/10-o(1)$. Below this split, the margins in \eqref{blend} are at least
\[
 4g-\frac{129}{20}\xi-o(1)\ge\frac{31}{20}\xi-o(1),\qquad
 \frac7{26}+3g-\frac{43}{10}\xi-o(1)\ge\frac7{26}+\frac{17}{10}\xi-o(1).
\]

Finally, Proposition~\ref{unequal} allows $H\le N^{1/8+\lambda}$ with $\lambda=\min\{\xi/8,1/720\}$. In its proof the two terms from the minimum have exponents at most $-1/120+3\lambda$ and $-1/20+4\lambda$, up to $o(1)$. The diagonal and exceptional terms are $O(N^{-1/12+2\lambda+o(1)})$, and the term involving $\Delta$ is $O(N^{4\lambda-\xi+\omega+o(1)})$. All these exponents are negative for $0<\omega<\xi/4$.

\begin{proposition}\label{jointprop}
Use the analytic inputs of Section~\ref{density}.
With the conventions of \eqref{scales}--\eqref{mask} and the products defined in Section~\ref{input}, for every fixed $0<\kappa<1/132$ there exists $\eta>0$ such that
\begin{equation}\label{jointestimate}
 \mathcal S(\beta_*,\delta_*)=
 \sum_{|k|>N^\kappa}\K_{b^*}(k;F^\circ,G^\circ)+O(N^{1-\eta}).
\end{equation}
The saving is uniform over the cells for fixed parameters. The same formula holds after removing any $N^{1/156}$ further polynomially bounded modes, or a set of cardinality satisfying \eqref{crit} with a fixed margin.
\end{proposition}

\begin{proof}
First use \eqref{pois} and \eqref{trim} for the full sum. Next apply \eqref{prim} and the smooth restriction from Section~\ref{inv}. Thus we have the full sum with $b^*$ in place. The zero frequency is excluded since $ac>1$. By Theorem~\ref{sparse} we can delete any set satisfying \eqref{crit} even after imposing this multiplier. When $AC$ is close to $N$, the last constraint in \eqref{crit} can be too restrictive for the entire low band.

Theorem~\ref{BVsave} applies to $M_*$ because its total variation is bounded independently of the radii for fixed $\Sigma$. It removes the low modes and gives the additional sparse deletion. The same argument applies to the real part if the extra deleted set is asymmetric.
\end{proof}

\paragraph{Support after the deletions.}
For any surviving term, up to a tail $O_J(N^{-J})$ summed over all modes, \eqref{stripk} requires
\begin{align}
 |k|&\le(a+c)/2-c\rho_B-a\rho_D+N^\omega ac/N,\label{outer}\\
 |k+a\sigma|&\ge a\rho_D-c/2-N^\omega ac/N
 \qquad(\sigma\in\Sigma\cap(-1/2,1/2)).\label{inner}
\end{align}
We use representatives of $\Sigma$ in $[-1/2,1/2]$. By \eqref{scales},
$a\rho_D\gg N^{1/3-0.9(2/15+\epsilon_0)}/L$.
This exponent exceeds $0.21$ and $N^\omega ac/N=o(1)$. Thus \eqref{outer} proves the claimed edge exclusion uniformly.

\begin{remark}\label{growing}
The construction also permits all reduced centers of denominator at most $N^\delta$ for some sufficiently small fixed $\delta>0$, chosen after the strict margins. To verify the dependence, take $\delta<\nu/10$. The slots consist of units at these denominators. The intervals for each spectrum are disjoint by spacing $N^{-2\delta}$ and $\tau_E\le13/14$. In \eqref{expl} the local zero count and contour bounds for a primitive inducing character cost powers of $\log(q(2+|t|))$. The character expansion costs at most $q$ in absolute coefficient sum, and \eqref{cgl} introduces a factor at most $q^2$ up to subpower losses in the relevant range. The separation \eqref{zf} is uniform. Thus each fixed-margin saving in Lemma~\ref{packet} is retained up to a factor $N^{O(\delta)+o(1)}$.

There are $O(N^{2\delta})$ centers. Summing the individual errors in \eqref{normtrim} costs at most that factor. The supremum and derivative estimates for the retained functions cost $N^{2\delta+o(1)}$ by interval inversion. In the model estimate \eqref{model} keep the factor $q$ in $|i|\ll qjA\rho$. The absolute sum of the Fourier coefficients of $M_*$ is $O(N^{2\delta})$. All these losses are polynomial in $N^\delta$ with exponents bounded independently of $\delta$. The variation of $M_*$ is $O(N^{2\delta})$ as well, so \eqref{dftexact} and \eqref{bcband} incur at most this further factor. The number of uses of the estimates is bounded in terms of $\theta$ and the fixed margins. The cutoffs at $Q$ and the choice of $\epsilon_0$ are unchanged. Taking $\delta$ small enough preserves a power saving in \eqref{jointestimate} and in the additional sparse deletion.
\end{remark}

\section{The signed switching identity}\label{sieve}
We now construct the arithmetic sum that gives the cells in Theorem~\ref{target}. For functions of the summands set
\begin{equation}
 C(A,B)=\sum_{\substack{n+m=N\\n,m\in\Ip}} A(n)B(m),
 \qquad \overline A=\frac{1}{|\Ip|}\sum_{n\in\Ip}A(n).
\end{equation}
Here $|\Ip|$ is the number of integer points. Let $P$ denote the prime indicator, $\Pl$ the least prime factor, and $\lambda(n)=(-1)^{\Omega(n)}$ with multiplicities included. Let $M(n)$ count the prime factors in $[N^{1/10},N^{1/3})$, again with multiplicity. We call these factors marked. The letters $\mathsf W,\mathsf G$ below denote arithmetic weights, distinct from the smooth cutoff $W$ and the interpolant $G$. For primes $r_i$ define
\begin{align}
 \mathsf W(n)&=\one_{\Pl(n)\ge N^{1/10}}(1-M(n)/2),
 &\mathsf U(n)&=\one_{\Pl(n)\ge N^{1/4}},\nonumber\\
 \mathsf H(n)&=\one_{n=r_1r_2r_3,\ N^{1/10}\le r_1<N^{1/3}\le r_2\le r_3},
 &\mathsf G&=\lambda \mathsf W,\qquad \mathsf K=\lambda \mathsf U .\label{markweights}
\end{align}
The direct and switched sums are combined with the same coefficient in both expressions
\begin{equation}\label{DE}
 D'=C(P,\mathsf W)-\tfrac12 C(\mathsf H,\mathsf U),\qquad
 E'=C(P,\mathsf G)-\tfrac12 C(\mathsf H,\mathsf K).
\end{equation}
In particular, unsigned means that no Liouville factor has been inserted. The weight $1-M/2$ itself can be negative.

Let $R_c=R_c(N)=C(P,P)$. With both summands in $\Ip$ as before, define
\begin{equation}\label{loss}
 A_{\rm loss}
 =\sum_{\substack{p+m=N,\ p\ {\rm prime}\\ \Pl(m)\ge N^{1/10}\\
               \Omega(m)\ge3\ {\rm odd}}}(M(m)-2)_+
   +\sum_{\substack{n+m=N\\\mathsf H(n)=1,\ \mathsf U(m)=1\\\Omega(m)=3}}1 .
\end{equation}
Then
\begin{equation}\label{diff}
 D'-E'=2R_c-A_{\rm loss}.
\end{equation}
Indeed, only odd orders of $m$ survive in $D'-E'$. On the direct side a prime in $\Ip$ gives coefficient two for large $N$. On the rough support, three unmarked prime factors would give $m\ge N$. Hence a composite of odd order has at least one mark. With exactly one mark it must be a triple counted by $\mathsf H$. Its coefficient $+1$ cancels the switched prime term after exchanging the two summands. Two marked factors give zero and three or more give $2-M(m)$. On the switched side $\mathsf U(m)=1$ forces $\Omega(m)\le3$. Its remaining contribution is the negative of the second sum in \eqref{loss}. This proves \eqref{diff} and the first inequality of \eqref{twobounds}.

\section{The unsigned Chen estimate}\label{chen:section}

Put $z=N^{1/10}$ and $y=N^{1/3}$. In this section $D_{\rm dir}=C(P,\mathsf W)$ and $S_0=C(\mathsf H,\mathsf U)$. Thus $S_0$ counts the pairs with $n=r_1r_2r_3$, where the $r_i$ are primes satisfying $z\le r_1<y\le r_2\le r_3$, and with $\Pl(N-n)\ge N^{1/4}$. Both summands are in $\Ip$. The ordering counts each such $n$ once, including the case $r_2=r_3$.

\begin{proposition}\label{chen:unsigned}
Uniformly as $N$ tends to infinity through even integers,
\begin{equation}\label{chen:lower}
 \liminf_{\substack{N\to\infty\\2\mid N}}\frac{D'}{X_N}
 \ \ge\ 2(\log 2-K_0-J_H)>0.344740 ,
 \qquad D'=D_{\rm dir}-\tfrac12S_0,
\end{equation}
where $K_0$ and $J_H$ are the integrals in \eqref{chen:K} and \eqref{chen:JH}.
\end{proposition}

\begin{proof}
We follow Chen's switching method as presented in \cite[Section~3]{chen}. Here we use $z=N^{1/10}$ and the weights in \eqref{markweights}. We keep track of the primes dividing $N$ explicitly.

\paragraph{Sieve normalization.}
Let $D_*=\sqrt N/T^{B_*}$ with $B_*$ sufficiently large. The sifting primes are those coprime to $N$, with density $1/(p-1)$. For $v=z$ or $v=\sqrt{D_*}$, Mertens' theorem gives
\begin{equation}\label{chen:product}
 V_N(v)=\prod_{\substack{p<v\\p\nmid N}}\left(1-\frac1{p-1}\right)
 =(1+o(1))\frac{\e^{-\gamma}\Sg}{\log v}.
\end{equation}
Indeed division by $\prod_{p<v}(1-1/p)$ gives the corresponding factors of $\Sg$. The omitted tail is uniform since $\sum_{p\mid N,\,p\ge v}1/p\ll T/v$. Here $\gamma$ is Euler's constant.

For a nonnegative sequence with divisibility counts $X/\vp(d)+R_d$ at squarefree $d$ composed of the sifting primes below $v$, the linear sieve at level $D$ and parameter $s=\log D/\log v$ gives lower and upper main terms
\begin{equation}\label{chen:lin}
 XV_N(v)\big(f_{\rm lin}(s)+o(1)\big),\qquad
 XV_N(v)\big(F_{\rm lin}(s)+o(1)\big),
\end{equation}
with an additional error bounded by $T^{O(1)}\sum_{d\le D}|R_d|$ over those $d$. We only use $s$ in a compact subinterval of $(1,\infty)$.

We use the linear sieve of Friedlander and Iwaniec \cite[Theorem 11.12]{FI}, in the normalization of \cite[Theorem 2]{chen}. The remainder includes $d=1$, so the nominal mass $X$ may differ from the actual total by $R_1$. To reduce to a fixed density, assign density zero at $2$ and density $1/(p-1)$ at every odd prime. For each odd $p\mid N$ below $v$, append to each sequence element an independent indicator of mean $1/(p-1)$, using the probabilities of the configurations as weights. The sieve at these primes now tests the appended indicators. This is a finite weighted sequence with prescribed events, as allowed in that theorem. If $d=d_1d_2$ with $(d_1,N)=1$ and $d_2\mid N$ odd, the new error is $R_{d_1}/\vp(d_2)$. The sifted mass acquires the factor $\prod_{2<p<v,\,p\mid N}(1-1/(p-1))$. Its inverse and $\sum_{d_2\mid N} \mu^2(d_2)/\vp(d_2)$ are bounded by powers of $T$, by comparison with Euler products over $p\le N$. Dividing out the factor proves \eqref{chen:lin}. For varying $s$, one may decrease $D$ to $v^{s'}$ with $s'\le s$ on a fixed finite mesh, then let the mesh size tend to zero. The sieve functions are continuous in the range used, and the same remainder majorant works on every mesh.

\paragraph{The direct sum.}
Let $X_P=\sum_{p\in\Ip}1\sim N/T$, where $p$ runs over primes. For every fixed $A_0>0$, taking $B_*$ sufficiently large gives
\begin{equation}\label{chen:bv}
 \sum_{\substack{d\le D_*\\(d,N)=1}}
 \left|\sum_{\substack{p\in\Ip\\p\equiv N\bmod d}}1
            -\frac{X_P}{\vp(d)}\right|\ll_{A_0} N T^{-A_0}.
\end{equation}
This is Bombieri--Vinogradov \cite[Theorem 17]{tao} with partial summation. More explicitly, one can integrate the summed absolute discrepancies for the von Mangoldt function over endpoints in $[N/L,N]$, since $D_*$ is admissible throughout on increasing $B_*$. Deleting higher prime powers costs $O(D_*\sqrt N\,T^2)$ in total, and every prime in $\Ip$ exceeds $D_*$.

Outside $O(T)$ choices of $p\mid N$, the integer $N-p$ is coprime to $N$. Its marked factors in $[z,y)$ have bounded total multiplicity. Counting each marked prime only once costs $O(N\sum_{r\ge z}r^{-2})=o(X_N)$, by counting multiples of squares. Apply the lower sieve to $N-p$ at level $D_*$ and the upper sieve to those $N-p$ divisible by a marked prime $r\nmid N$ at level $D_*/r$, both with sifting limit $z$. In the latter sieve the mass is $X_P/(r-1)$ because $r\ge z$. The combined errors are $o(X_N)$ by \eqref{chen:bv}, since in a modulus $rd$ the prime $r$ is the unique prime factor at least $z$. Hence, writing $s_*=\log D_*/\log z$,
\begin{equation}\label{chen:direct}
 D_{\rm dir}\ge X_P V_N(z)\left[
 f_{\rm lin}(s_*)-\frac12\sum_{\substack{z\le r<y\\r\nmid N,\ r\ {\rm prime}}}
 \frac{F_{\rm lin}(s_*-\log r/\log z)}{r-1}
 \right]-o(X_N).
\end{equation}
The parameters tend to $5$ for the lower sieve and lie in $[5/3-o(1),4]$ for the upper sieve. The sum of $1/(r-1)$ is bounded, so the mesh argument in \eqref{chen:lin} gives a vanishing relative error in the combined main terms.

Write $f_{\rm lin}(s)=2\e^\gamma l(s)/s$ and $F_{\rm lin}(s)=2\e^\gamma u(s)/s$. The equations $(sF_{\rm lin}(s))'=f_{\rm lin}(s-1)$ and $(sf_{\rm lin}(s))'=F_{\rm lin}(s-1)$ on $s>1$ and $s>2$, respectively, with the initial values in \cite[eqs.~(8)--(11)]{chen}, give $u(s)=1$ on $1<s\le3$ and
\begin{align}
 u(s)&=1+\int_2^{s-1}\frac{\log(t-1)}{t}\dd t
       \quad(3\le s\le4),\\
 l(5)&=\log4+\int_2^3\frac{\log(t-1)}{t}\log\frac4{1+t}\dd t .
\end{align}
Using \eqref{chen:product} and Mertens' theorem with $v=\log r/\log z$ in \eqref{chen:direct} gives
\begin{align}
 \frac{D_{\rm dir}}{X_N}
 &\ge 4l(5)-2\int_1^{10/3}
       \left(\frac1v+\frac1{5-v}\right)u(5-v)\dd v-o(1)
   =2(\log2-K_0)-o(1),\label{chen:dval}\\
 K_0&=\int_2^3 \frac{\log(t-1)}{t}
                  \log\frac{(1+t)(4-t)}4\dd t .\label{chen:K}
\end{align}
Indeed the integral with $u$ replaced by $1$ is $\log8$. In the correction, fixing $2\le t\le3$ leaves $1\le v\le4-t$ and inner integral $\log(4(4-t)/(1+t))$.

\paragraph{The switched sum.}
Enlarge the range to $1\le n<N$ with $\mathsf H(n)=1$, and write $X_H$ for the number of these $n$. Bounding the number of choices for $r_3$ by $\pi(N/(r_1r_2))$, with $r_2\le\sqrt{N/r_1}$, gives
\begin{align}
 X_H&\le (J_H+o(1))N/T,\\
 J_H&=\int_{1/10}^{1/3}\int_{1/3}^{(1-u)/2}
        \frac{\dd v\,\dd u}{uv(1-u-v)}
     =\int_{1/10}^{1/3}\frac{\log(2-3u)}{u(1-u)}\dd u .\label{chen:JH}
\end{align}
Here $u=\log r_1/T$ and $v=\log r_2/T$. The prime number theorem is uniform since $N/(r_1r_2)\ge N^{1/3}$. Partial summation over the first two primes gives the integral, with bounded integrand on the closed triangle.

We verify the distribution estimate
\begin{equation}\label{chen:bvH}
 \sum_{\substack{d\le D_*\\(d,N)=1}}
 \left|\sum_{\substack{1\le n<N\\n\equiv N\bmod d}}\mathsf H(n)
                -\frac{X_H}{\vp(d)}\right|\ll_{A_0} NT^{-A_0}
\end{equation}
for any fixed $A_0>0$ and large enough $B_*$. Partition $r_1$ into $O(T^{b+1})$ intervals $[V,V(1+T^{-b}))$ cut at the prescribed endpoints, with an integer $b>A_0+3$. In each interval enlarge the product condition to $r_2r_3\le N/V$. The union adds only integers in $[N,N(1+T^{-b})]$, each counted once by uniqueness of the ordered prime factors. Their total cost in \eqref{chen:bvH}, including their principal terms, is
\begin{equation}
 \ll\sum_{d\le D_*}\left(1+\frac{NT^{-b}}{d}
                       +\frac{1+NT^{-b}}{\vp(d)}\right)
 \ll D_*+(1+NT^{-b})T.
\end{equation}
The enlarged count in each interval is a convolution of a prime interval with the indicator of products $y\le r_2\le r_3$, $r_2r_3\le N/V$. Both sequences are bounded with support bounds $2V$ and $N/V$, each polynomially large. The prime interval satisfies the Siegel--Walfisz condition of \cite[Theorem 16]{tao} by differencing endpoints for logarithmic moduli and the trivial progression bound for larger ones. An extra coprimality test against an integer at most $N$ removes $O(T)$ primes. The convolution theorem therefore gives an arbitrary logarithmic saving per interval on increasing $B_*$. To replace its principal term by the unrestricted mass divided by $\vp(d)$, note that each product sharing a prime factor with $d$ is divisible by a prime at least $z$. There are $O(NT/z)$ such products even in the union, so the total correction is $O(NT^2/z)$. This proves \eqref{chen:bvH}.

Apply the upper sieve to $N-n$ at level $D_*$ with sifting limit $\sqrt{D_*}\le N^{1/4}$, omitting divisors of $N$. This enlarges the count defining $S_0$. Since $F_{\rm lin}(2)=\e^\gamma$ and $\log\sqrt{D_*}\sim T/4$, equations \eqref{chen:product}, \eqref{chen:lin} and \eqref{chen:bvH} imply
\begin{equation}\label{chen:sval}
 S_0\le(4J_H+o(1))X_N .
\end{equation}

\paragraph{Rational bounds for the constants.}
Put $P_{25}(x)=\sum_{i=1}^{25}(-1)^{i+1}x^i/i$. The alternating series gives
$0\le\log(1+x)\le P_{25}(x)$ on $[0,1]$. Define
\begin{equation}
 B_{25}(x)=\sum_{j=0}^{24}\left(x^j+\tfrac12(-x/2)^j\right)
                         +\tfrac{10}{3}x^{25}.
\end{equation}
On $[0,7/10]$ the remainder $x^{25}/(1-x)$ is at most $(10/3)x^{25}$, and the degree-$24$ alternating geometric sum bounds $(2+x)^{-1}$ from above. Hence $B_{25}$ majorizes $(1-x)^{-1}+(2+x)^{-1}$ there. In \eqref{chen:K} put $x=t-2$ and in \eqref{chen:JH} put $x=1-3u$. We obtain
\begin{align}
 K_0&\le \int_0^1 P_{25}(x)
             \frac{P_{25}((2+x)(1-x)/4)}{2+x}\dd x
             <\frac{29780}{10^6},\label{Kcert}\\
 J_H&\le \int_0^{7/10}P_{25}(x)B_{25}(x)\dd x
             <\frac{490996}{10^6}.\label{Jcert}
\end{align}
Both integrands are polynomials since $P_{25}(0)=0$. The rational comparisons follow by replacing each monomial $x^j$ by $b^{j+1}/(j+1)$ for the corresponding upper endpoint $b$. The first five terms of $2\operatorname{arctanh}(1/3)$ give
\[
 \log 2>2\sum_{j=0}^4\frac{1}{(2j+1)3^{2j+1}}>\frac{693146}{10^6}.
\]
Consequently $2(\log 2-K_0-J_H)>2(693146-29780-490996)/10^6=0.344740$.
Together with \eqref{chen:dval} and \eqref{chen:sval} this proves \eqref{chen:lower}.
\end{proof}

\section{Reduction to a sum over rough composite pairs}\label{balanced}

For a smooth real function $f$ of compact support on $[0,\infty)$ put
\begin{equation}\label{smooth}
 U_f(n)=\sum_{d\mid n}\mu(d)f(\log d/T).
\end{equation}
Fix $b_1=0.35$, $b_2=0.12$ and $\theta_0=0.005$.
Choose $f_0$ equal to one on $[0,1/3]$ and zero on $[b_1,\infty)$,
and $l_0$ equal to one on $[0,1/10]$ and zero on $[b_2,\infty)$,
both smooth. Define
\begin{align}
 Z(m)&=\left(\sum_{\substack{d\mid m\\(d,N)=1}}
             \mu(d)l_0(\log d/T)\right)^2=\sum_{e\mid m}z_e,\label{Z}\\
 \mathcal P&=\{s\text{ prime}:N^{0.13}<s\le N^{0.16},\ s\nmid N\},&
 h&=\sum_{s\in\mathcal P}\frac1{s-1},\qquad
 J(m)=\frac1h\sum_{\substack{s\in\mathcal P\\ s\mid m}}1,\nonumber\\
 V(m)&=Z(m)(1-J(m)),&
 \mathsf G_*&=\mathsf G+V,\qquad \mathsf K_*=\mathsf K+V.\label{stars}
\end{align}
Here $h\sim\log(0.16/0.13)$ by Mertens' theorem, since the omitted prime
divisors of $N$ have reciprocal sum $O(TN^{-0.13})$ in this range.
In particular $J(m)\ll1$ for $m\le N$. Both $\mathsf G_*$ and $\mathsf K_*$ vanish
at primes in $\Ip$. We use the following weight on composite pairs
\begin{equation}\label{swweight}
 B_0(n,m)=-U_{f_0}(n)\mathsf G_*(m)-\tfrac12 \mathsf H(n)\mathsf K_*(m).
\end{equation}

\begin{proposition}\label{long}
Fix $0<\theta\le\theta_0$ and $0<\xi<1/12$. Let
$\mathcal L_N(\theta,\xi)$ be the sum of $B_0(n,m)$ over $n+m=N$,
$n,m\in\Ip$, with both summands composite, $nm$ squarefree and
$\Pl(nm)>N^\theta$. Impose also the following restriction. Write
$n=ab$, $m=cd$, taking $a,c$ to be the largest divisors of $n,m$
at most $\sqrt n,\sqrt m$, respectively, and require
\begin{equation}\label{ranges}
 N^{1/3}/L\le a\le N^{1/2-\xi},\qquad
 N^{1/10}\le c\le N^{1/2-\xi}.
\end{equation}
Then
\begin{equation}\label{longerror}
 E'=\mathcal L_N(\theta,\xi)+O(\sqrt\theta\, X_N)
      +O_\theta(\xi X_N)+o_{\theta,\xi}(X_N).
\end{equation}
The first implied constant is independent of both cutoffs.
For each contributing pair $a,c$, the congruence for $b$ has
$\gg N^{2\xi}$ positions in the central interval before any further
factor restrictions.
\end{proposition}

\subsection{Distribution of rough products}\label{arith}
For $A=P,\mathsf H,\mathsf G,\mathsf K$ we have $\sum_{m\in\Ip}|A(m)|\ll N/T$.
There are at most nine prime factors. Sum over one prime last, using
$\pi(y)\ll y/\log y$ for $y\ge N^{1/10}$ and the bounded reciprocal
sum over $[N^{1/10},N]$ for each remaining factor.
For fixed $A_0,C_0>0$ and $0<\sigma_0<1/2$ we use
\begin{equation}\label{bv}
 \sum_{d\le N^{1/2-\sigma_0}}\tau(d)^{C_0}
 \left|\sum_{\substack{m\in\Ip\\m\equiv N\bmod d}} A(m)
       -\frac{\one_{(d,N)=1}}{\vp(d)}\sum_{m\in\Ip}A(m)\right|
 \ll N T^{-A_0},
\end{equation}
where $\tau$ denotes the divisor function. The same estimate holds for bounded weights on a fixed number of primes $\ge N^{\theta_1}$, with $\theta_1>0$ fixed, piecewise smooth with bounded first derivatives in their logarithmic proportions and cut out by finitely many fixed linear inequalities in those coordinates.

We first explain the reduction to the Bombieri--Vinogradov theorems
\cite[Theorems 16--17]{tao}. The contribution with $(d,N)>1$
is $O(N^{9/10+o(1)})$. Each contributing $m$ shares a prime at least
$N^{1/10}$ with $N$, and the moduli divide the positive integer $N-m$.
For $(d,N)=1$, replacing the mass coprime to $d$ by the full mass in
the principal average costs $O(N^{9/10}T/\vp(d))$ per modulus.
We use $\sum_{d\le N}\tau(d)^j/\vp(d)\ll T^{O_j(1)}$ for each fixed
$j$, by the Euler product and Mertens' theorem. For reduced progressions
it suffices to prove the unweighted bound with arbitrary logarithmic
saving. Indeed each discrepancy is $O(N/\vp(d))$ by boundedness,
so Cauchy--Schwarz applied to its two square roots inserts the divisor
weight.

For a single prime use \cite[Theorem 17]{tao} at endpoints between
$N/L$ and $N$, followed by partial summation to remove the logarithm.
Prime powers of exponent at least two have total weight
$O(N^{1/2}T^2)$ and are negligible even after multiplication by the
number of moduli. For products of two or more primes, sum over labelled
prime tuples, using the symmetric weight divided by the factorial of
the number of factors. For $\mathsf H$ the symmetric condition is that exactly
one prime lies in $[N^{1/10},N^{1/3})$ and the other two are at least
$N^{1/3}$. Repeated factors affect $O(N^{9/10})$ integers by summing
$N/p^2$ over $p\ge N^{1/10}$. The same divisor bound at $N-m$
and the harmonic sum over moduli absorb these errors.

Partition each prime interval at the fixed thresholds and into $O(T^{D_0+1})$ intervals
of ratio at most $1+T^{-D_0}$. Boxes meeting a product endpoint of
$\Ip$ can be discarded. Their products inside $\Ip$ lie in strips of
total length $O(NT^{-D_0}+1)$, with bounded multiplicity.
The progression cost is $O(NT^{-D_0/2+O(1)})$ by Cauchy--Schwarz
and $\sum_{u\le N}\tau(u)^2\ll NT^3$. The principal averages cost
$O((NT^{-D_0}+1)T^{O(1)})$. Choose $D_0$ sufficiently large.
For each interior box apply \cite[Theorem 16]{tao} to the convolution
of one prime interval and the product of the others. Both sequences
are bounded, their support bounds are at least $N^{1/10}$ and the
product of those bounds is $O(N)$. The single prime interval satisfies
the required Siegel--Walfisz estimate by differencing endpoints for
polylogarithmic moduli and trivial counting for larger moduli.
An extra coprimality restriction of polynomial modulus removes $O(T)$
primes. Arbitrary logarithmic savings absorb the polynomial number
of boxes in $T$. This proves \eqref{bv}.

For the stated extension replace $1/10$ by $\theta_1$ in the roughness and repeated-factor estimates. On boxes meeting an extra boundary, fix every prime but one having nonzero coefficient in the boundary equation. If the fixed primes have product $z$, the uncertain variable lies in an interval of length $O(NT^{-D_0}/z)$ plus rounding. The reciprocal masses of $z$ are bounded at fixed $\theta_1$, with $O(N^{1-\theta_1})$ choices counted with multiplicity. This gives $O(NT^{-D_0}+N^{1-\theta_1})$ boundary tuples. The same divisor moment argument absorbs them, as well as the $O(T^{-D_0})$ error from freezing each smooth weight. Order conditions on the primes are included among the linear inequalities.

\subsection{Removing primes from both arguments}
For the smooth test in \eqref{smooth} we need
\begin{equation}\label{typeone}
 C(U_{f_0},\mathsf G)=o(X_N).
\end{equation}
By \eqref{bv} the coefficient of $\sum_{m\in\Ip}\mathsf G(m)$ in the main term
is $\sum_{(d,N)=1}\mu(d)f_0(\log d/T)/\vp(d)$. To evaluate it, write
$d\mapsto\one_{(d,N)=1}\mu(d)/\vp(d)$ as the Dirichlet convolution
of $d\mapsto\mu(d)/d$ with $h_N$, where
\begin{equation}
 \sum_{j\ge1}h_N(j)j^{-s}
 =\prod_p\frac{1-\one_{p\nmid N}p^{-s}/(p-1)}{1-p^{-1-s}} .
\end{equation}
At $s=0$ this product is $\Sg$. Also
$\sum_j |h_N(j)|\ll\Sg$ and
$\sum_j |h_N(j)|\log j\ll\Sg(1+L)$.
For $p\nmid N$ the absolute local tail is $1/(p-1)^2$, with logarithmic
moment $O((\log p)/p^2)$. For $p\mid N$ the coefficients are
nonnegative and the local logarithmic moment, divided by the local
mass, is $\log p/(p-1)$. Sum up to $T$ by Mertens' theorem and use
$\sum_{p\mid N}\log p\le T$ above $T$.

For every fixed smooth test $f$ of compact support as above,
uniformly for $v\ge0$,
\begin{equation}\label{smoothmean}
 \sum_{j\ge1}\frac{\mu(j)}j f(v+\log j/T)
 =-\frac{f'(v)}{T}+O_f(T^{-2}).
\end{equation}
In fact $M_0(u)=\sum_{j\le\exp u}\mu(j)/j$ decays faster than any
inverse power as $u\to\infty$ by the classical prime number theorem
for $\mu$. Its integral over $[0,\infty)$ equals one, by letting
$s\downarrow0$ in its Laplace transform $1/(s\zeta(1+s))$.
Partial summation and Taylor's theorem give \eqref{smoothmean}.
Convolving, we obtain
$-\Sg f_0'(0)/T+O(\Sg(1+L)/T^2)$ for the required coefficient.
Now $f_0'(0)=0$, which proves \eqref{typeone}.

In \eqref{Z}, grouping the two divisors by their least common multiple
gives squarefree $e\le N^{2b_2}$, coprime to $N$, with prime factors
at most $N^{b_2}$ and $|z_e|\ll\tau(e)^2$.
The primes in $\mathcal P$ are larger. For $A=P,\mathsf H$, the applications
of \eqref{bv} to $C(A,Z)$ and $C(A,ZJ)$ give the same main term
\begin{equation}
 \left(\sum_{e}\frac{z_e}{\vp(e)}\right)\sum_{n\in\Ip}A(n),
\end{equation}
since $h^{-1}\sum_{s\in\mathcal P}1/(s-1)=1$.
The largest modulus is at most $N^{2b_2+0.16}=N^{0.40}$, and combining
terms of a given modulus gives a divisor-bounded coefficient. Thus
$C(P,V)=C(\mathsf H,V)=o(X_N)$.

To pair $V$ with $U_{f_0}$, put $f_d=\mu(d)f_0(\log d/T)$. Counting
residue classes gives
\begin{equation}\label{firststar}
 C(U_{f_0},V)=|\Ip|\sum_{(d,e)=1}\frac{f_d z_e}{de}
 \left(1-\frac1h\sum_{\substack{s\in\mathcal P\\s\nmid d}}\frac1s\right)
 +O(N^{0.75+o(1)})=o(X_N).
\end{equation}
Any prime common to $d$ and $es$ makes the two congruences incompatible,
as $(es,N)=1$. Each compatible tuple costs $O(1)$ in rounding and
$b_1+2b_2+0.16=0.75$. The parenthesis is $O(TN^{-0.13})$
by comparison with $h$, while the two absolute harmonic sums cost
only powers of $T$. On $\Ip$ we have
$P-U_{f_0}=-\one_{\rm composite}U_{f_0}$. Therefore
\begin{align}
 E'&=C(P-U_{f_0},\mathsf G_*)-\tfrac12 C(\mathsf H,\mathsf K_*)+o(X_N)\nonumber\\
   &=\sum_{\substack{n+m=N,\ n,m\in\Ip\\ n,m\ {\rm composite}}}
      B_0(n,m)+o(X_N).\label{exactmain}
\end{align}
The second equality uses the vanishing of both corrected weights at primes.

\subsection{Uniform estimates for small prime factors}\label{cost}
We prove
\begin{align}
 \sum_{\substack{n+m=N\\ n,m\in\Ip}}|B_0(n,m)|&\ll X_N,\label{abs}\\
 \sum_{\substack{n+m=N,\ n,m\in\Ip\\ \Pl(nm)\le N^\theta}}|B_0(n,m)|
       &\ll \sqrt\theta\,X_N\qquad(0<\theta\le\theta_0).\label{tail}
\end{align}
The support of $\mathsf G$ can include a prime between $N^{1/10}$ and $N^{b_2}$.
For this reason we use a second square $Z_1$ defined as in \eqref{Z},
with $l_0$ replaced by a fixed smooth function supported on
$[0,\theta_0]$ and equal to one at zero. It is one throughout the
supports of $\mathsf G$ and $\mathsf K$. Since $\mathsf G,\mathsf K,J$ are bounded,
\begin{equation}
 |B_0(n,m)|\ll (|U_{f_0}(n)|+\mathsf H(n))(Z(m)+Z_1(m)).
\end{equation}

\paragraph{Divisibility model.}
For products of divisor sums involving squarefree divisors, the main
term from counting residue classes equals $|\Ip|$ times the expectation
for $n$ uniform modulo each relevant prime, independently across primes,
and $m=N-n$. If the largest divisors in the sums are $D_i$ and
coefficients are divisor-bounded, rounding costs
$O(N^{o(1)}\prod_iD_i)$ by counting tuples. A fixed additional
congruence costs no extra factor. This comparison is applied to the
finite divisor sums before any Fourier expansion.

At $p\le N^{b_2}$ with $p\nmid N$, the indicators for divisibility of
$n,m$ take values $(1,0),(0,1),(0,0)$ with probabilities
$1/p,1/p,1-2/p$. Each is bounded by the corresponding probability
for two independent indicators of mean $1/(p-1)$ times
$(p-1)^2/(p(p-2))$. The product of the comparison factors is bounded
since $N$ is even. At all other primes only the $n$ indicator is used,
with mean $1/p$. Thus for a nonnegative function of the $n$ indicators
times one of the $m$ indicators the expectation is bounded by a constant
times the product of their expectations in this independent model.

\paragraph{Smooth squares.}
Let $X_p$ be independent indicators with the prescribed means
$u_p\in\{1/p,1/(p-1)\}$, where $u_2=1/2$ if the prime $2$ is used.
For a subset $\mathcal S$ of primes at most $N^b$ and a smooth test
$f$ supported on $[0,b]$, put
\begin{equation}
 Y_f=\sum_{d:\ p\mid d\Rightarrow p\in\mathcal S}
   \mu(d) f(\log d/T)\prod_{p\mid d}X_p,\qquad
 D_{\mathcal S}=\prod_{p\in\mathcal S}(1-u_p).
\end{equation}
Then
\begin{equation}\label{forcedm}
 \mathbb E|Y_f|^2\ll_f D_{\mathcal S},\qquad
 \mathbb E(X_p|Y_f|^2)\ll_f D_{\mathcal S}
        \frac{(\log p/T)^2}{p}\qquad(p\in\mathcal S).
\end{equation}
Extend $f$ smoothly with compact support to $\mathbb R$. Fourier
inversion expresses $Y_f$ as an integral with rapidly decreasing
weight against $F_t=\prod_{p\in\mathcal S}(1-X_p\exp(it\log p/T))$.
Terms with product exceeding $N^b$ vanish after integration. We have
\begin{equation}
 \mathbb E|F_t|^2
 =D_{\mathcal S}\prod_{p\in\mathcal S}
   \left(1+\frac{u_p}{1-u_p}|1-\exp(it\log p/T)|^2\right)
 \ll_b D_{\mathcal S}(1+|t|)^{O(1)} .
\end{equation}
Up to $z=N^{b/(1+|t|)}$ this follows from
$\sum_{p\le z}(\log p)^2/p\ll(\log z)^2$ and
$|1-\exp(iv)|\le |v|$. Above $z$ use the bound two and
$\sum_{z<p\le N^b}1/p\ll1+\log(1+|t|)$, also when $z<2$.
Forcing $X_p=1$ in the sense of inserting $X_p$ in the expectation
costs an additional factor $O(t^2(\log p/T)^2/p)$, since the original
local expectation is at least $1-u_p\ge1/2$. Minkowski's inequality
gives \eqref{forcedm}.

\paragraph{Least prime factors.}
Take $Z'$ to be either $Z$ or $Z_1$. Use the two choices
\begin{equation}
 (Z^\dagger,v)=(Z',1)
 \quad\text{or}\quad
 (Z^\dagger,v)=\left(Z'\sum_{\substack{p\le N^\theta\\p\nmid N}}
                      \one_{p\mid\,\cdot},\ \theta^2\right).
\end{equation}
The second choice vanishes for $N^\theta<2$. Otherwise
$v\gg T^{-2}$ in either case. In the independent model,
$\mathbb E Z^\dagger\ll v\Sg/T$ by \eqref{forcedm} and
$\sum_{p\le N^\theta}(\log p)^2/p\ll(\theta T)^2$.
Indeed for fixed $b>0$,
\begin{equation}
 \prod_{\substack{p\le N^b\\p\nmid N}}
     \left(1-\frac1{p-1}\right)
 \ll_b \frac{\Sg}{T}
\end{equation}
by Mertens' theorem and
$\Sg\asymp\prod_{p\mid N}(1-1/p)^{-1}$. On the $n$ side
$D_{\mathcal S}\ll1/T$ when all primes to $N^{b_1}$ occur.
The comparison and \eqref{forcedm} now imply
\begin{align}
 C(|U_{f_0}|^2,Z^\dagger)&\ll v X_N,\nonumber\\
 C(\one_{p\mid\,\cdot}|U_{f_0}|^2,Z^\dagger)
 &\ll v X_N\frac{(\log p/T)^2}{p}
          +N^{2b_1+2b_2+\theta_0+o(1)}
       \qquad (p\le N^{\theta_0}).\label{swforced}
\end{align}
The second error summed over these primes has exponent at most
$2b_1+2b_2+2\theta_0+o(1)=0.95+o(1)$.

For $2\le z\le N^{\theta_0}$ we also have
\begin{equation}\label{roughmass}
 C(\one_{\Pl(\cdot)>z},Z^\dagger)
 \ll v\frac{\Sg N}{T\log z}.
\end{equation}
Majorize the indicator by the square formed with the smooth test of
$Z_1$, now allowing precisely the primes up to $z$, including those
dividing $N$. Its model mean is $O(1/\log z)$ by \eqref{forcedm}
and Mertens' theorem. Rounding costs
$N^{2\theta_0+2b_2+\theta_0+o(1)}$. With no condition on $n$ the
same argument gives $C(1,Z^\dagger)\ll v\Sg N/T$.

For $0<s\le\theta_0$ consider the band
$N^{s/2}<\Pl(n)\le N^s$. Summing \eqref{swforced} over $p\le N^s$
bounds the $Z^\dagger$-weighted square mass of $U_{f_0}$ on this
band by $O(vs^2 X_N)$, since any nonempty band has
$s\ge(\log 2)/T$. Its $Z^\dagger$-mass is $O(v X_N/s)$ by
\eqref{roughmass}, or by the unrestricted bound if $N^{s/2}<2$.
Cauchy--Schwarz gives $O(v\sqrt{s}\,X_N)$ for the weighted absolute
mass of $U_{f_0}$. Sum over $s=u2^{-j}$, $j\ge0$, for $0<u\le\theta_0$.
For $\Pl(n)>N^{\theta_0}$ use the unforced square estimate and
\eqref{roughmass}. As $\mathsf H$ is supported on this last range,
\begin{align}
 C(|U_{f_0}|\one_{\Pl(\cdot)\le N^u},Z^\dagger)
       &\ll v\sqrt u\,X_N,\label{smalln}\\
 C(|U_{f_0}|+\mathsf H,Z^\dagger)&\ll v X_N.\label{swboth}
\end{align}
Taking $v=1$ proves \eqref{abs} and bounds the part of \eqref{tail}
with $\Pl(n)\le N^\theta$. On the rest, any prime $p\le N^\theta$
dividing $m$ cannot divide $N$, since then $p\mid n$.
The second choice of $Z^\dagger$ therefore bounds the remaining
cost by $O(\theta^2 X_N)$, proving \eqref{tail}.

\subsection{The divisor ranges}
\begin{proof}[Proof of Proposition~\ref{long}]
Apply \eqref{tail} to \eqref{exactmain}. On the remaining pairs the
weights are $O_\theta(1)$, since each integer has at most
$\lfloor1/\theta\rfloor$ prime factors. Repeated factors cost
$O_\theta(N^{1-\theta})$ by summing $N/p^2$ over primes $p>N^\theta$.
A shared prime must divide $N$, so these pairs cost
$O_\theta(TN^{1-\theta})$. Hence we may suppose $nm$ squarefree,
and then $(nm,N)=1$.

If $n=pu$ with $p$ prime and $1<u\le N^{1/3}$, then
$p\ge N^{2/3}/L$, whence $U_{f_0}(n)=\sum_{d\mid u}\mu(d)=0$.
Also $\mathsf H(n)=0$, since the two smallest factors of a triple counted by
$\mathsf H$ have product at least $N^{1/10+1/3}$. Thus if the largest prime
of $n$ exceeds $N^{1/3}$, its cofactor must also exceed $N^{1/3}$
for a nonzero term. Otherwise multiply prime factors up to the first
crossing of $N^{1/3}$. This gives a divisor at most $N^{2/3}$ and
a complement at least $N^{1/3}/L$. In each case taking the smaller
divisor and then maximizing proves the lower bound for $a$.

If $m=qv$ with $q$ prime and $1<v<N^{1/10}$, then
$q>N^{9/10}/L$. The expression squared in $Z$ is
$\sum_{d\mid v}\mu(d)=0$ since $(m,N)=1$, and $\mathsf G(m)=\mathsf K(m)=0$.
In every other nonzero term either the largest prime and its
complement are both at least $N^{1/10}$, or multiplying prime
factors up to the first crossing of $N^{1/10}$ gives a divisor in
$[N^{1/10},N^{1/5}]$. This proves the lower bound for $c$.

For the upper bounds fix $u\in[N^{1/2-\xi},\sqrt N]$ with
$\Pl(u)>N^\theta$ and $(u,N)=1$. We have
\begin{equation}\label{strip}
 \#\{x:ux\in\Ip,\ \Pl(x(N-ux))>N^\theta\}
 \ll_\theta\frac{\Sg N}{uT^2}.
\end{equation}
Use two smooth squares of support exponent $\theta/2$, each with
test value one at zero. Use all primes to $N^{\theta/2}$ on $x$
and only those outside $N$ on $N-ux$. At each paired prime the
two excluded roots are distinct, since $u$ is invertible and the
prime does not divide $N$. The comparison in Section~\ref{cost}
and \eqref{forcedm} give model means $O_\theta(1/T)$ and
$O_\theta(\Sg/T)$ respectively. The rounding error is
$N^{2\theta+o(1)}$, admissible since $N/u\ge\sqrt N$.
A single such square on all primes gives
$\#\{u\le y:\Pl(u)>N^\theta\}\ll_\theta y/T$ uniformly for
$N^{1/2-\xi}\le y\le\sqrt N$. Partial summation yields
\begin{equation}
 \sum_{\substack{N^{1/2-\xi}\le u\le\sqrt N\\\Pl(u)>N^\theta}}
 \frac1u\ll_\theta \xi+1/T .
\end{equation}
Summing \eqref{strip} in both orientations proves the required
upper cutoffs at cost $O_\theta((\xi+1/T)X_N)$.

The designated divisors give a unique representation $ab+cd=N$.
Since $(a,c)=1$,
\begin{equation}\label{progression}
 b\equiv N a^{-1}\pmod c,\qquad d=(N-ab)/c .
\end{equation}
The interval $N/(aL)\le b\le (N-N/L)/a$ contains
$(1-2/L)N/(ac)+O(1)\gg N^{2\xi}$ integers in this residue class.
This completes the proof.
\end{proof}

\section{From composite pairs to prime intervals}\label{cell}
Fix $\theta,\xi$ in Proposition~\ref{long}. On the pairs retained there every prime is coprime to $N$. We may therefore use $Z=U_{l_0}^2$ without restricting the divisors and count all primes in the numerator of $J$, keeping the same normalizing denominator $h$. We use this convention also in the independent means below.

\subsection{Partition and weights}
Represent each summand by its increasing list of prime factors. Divide each prime range on a common logarithmic grid into $O(T^{D_0+1})$ intervals of ratio at most $1+T^{-D_0}$, for a sufficiently large fixed $D_0$, cutting additionally at each threshold in the weights. The number of variables is bounded in terms of $\theta$. The ordering, the choice of the two largest divisors below the respective square roots, and the cuts in \eqref{ranges} are determined by finitely many linear inequalities in the logarithms of the primes within each list. Discard boxes meeting an equality at a nonconstant boundary, including ordering ties, and require the product intervals to lie in $\Ip$. The retained prime intervals in any one list are pairwise disjoint. The remaining boxes are our cells. Freeze the smooth factors of $B_0$ from \eqref{swweight} at a point in each cell and call the resulting signed coefficient $w_j$.

To bound a discarded boundary in either list, fix all but a variable with nonzero coefficient in its defining equation. If $z$ is the product of the fixed variables, the remaining prime lies in an interval of length $O_\theta(NT^{-D_0}/z)$, with an additional rounding cost of one. The sum of $1/z$ is bounded in terms of $\theta$ by Mertens' theorem, and $z\ll N^{1-\theta}$ has bounded multiplicity. Each choice of the product determines the other summand. This bounds the total boundary cost by $O_\theta(NT^{-D_0}+N^{1-\theta})$. The same interval argument applies to prime integrals. The weights are bounded in terms of $\theta$ and the variation from freezing is $O_\theta(T^{-D_0})$ per tuple. Products with a common prime cannot occur in the correlation once primes dividing $N$ are excluded.

Group the primes in each selected divisor and its complement to obtain the four sequences in Section~\ref{input}. If necessary interchange the two summands, reflect $W(x/N)$, and exchange the lists so that $A\ge C$. The scales satisfy \eqref{scales}. Indeed, before reorientation the two lower bounds for the short factors are $N^{1/3}/L$ and $N^{1/10}$. Under the interchange the phase in \eqref{phi} changes sign modulo one by $\bar a/c+\bar c/a\equiv1/(ac)\pmod1$. Choose $W$ symmetric about $1/2$, equal to one inside the central interval except within strips of length $NT^{-D_0}$ in the $x$ variable, and zero outside. These strips cost $O_\theta(NT^{-D_0}+1)$. We obtain
\begin{equation}\label{cellsum}
 \mathcal L_N(\theta,\xi)=\sum_j w_j\mathcal S_j(\beta_j,\delta_j)+o_{\theta,\xi}(X_N).
\end{equation}
There are at most $T^{O_{\theta,D_0}(1)}$ cells. In particular an arbitrary logarithmic saving per cell, or a uniform power saving, suffices.

\begin{example}\label{splitexample}
The split described at the end of Section~\ref{input} occurs at a nonzero weight. Consider primes with logarithmic proportions close to $0.40,0.60$ on the first side, and to $0.35,\ 0.65\cdot13/28,\ 0.65\cdot15/28$ on the second, with product scales in the central interval. On the second side the largest divisor below the square root has exponent $0.35$. The two other primes form the stated split of the $D$-factor. Exactly one of the three primes lies below $N^{1/3}$. On the first side $U_{f_0}=1$ and $\mathsf H=0$. On the second $\mathsf G=-1/2$ and $V=1$. Thus $w_j=-1/2$ in this region. This describes the coefficient of a cell without assuming a solution to its additive equation.
\end{example}

\subsection{Simultaneous centering of the long factors}\label{center}
Use the densities, model and residuals of Section~\ref{input}. For a single cell put
\begin{equation}
 \mathcal M_j=\Sg\int W(x/N)(g_A*_\times g_B)(x)(g_C*_\times g_D)(N-x)\dd x,
\end{equation}
where $(f*_\times g)(x)=\int_0^\infty f(u)g(x/u)\dd u/u$.

\begin{proposition}\label{both}
Order the short scales either way. In both residuals one may replace $q\le Q$ in \eqref{piq} by a common denominator set $\mathcal Q$ satisfying
$\{1,\ldots,\lfloor Q\rfloor\}\subseteq\mathcal Q\subseteq\{1,\ldots,\lfloor 2Q\rfloor\}$. For every fixed $M$ one has
\begin{equation}\label{double}
 \mathcal S(\beta,\delta)
   =\mathcal M_j+\mathcal S(\beta_*,\delta_*)+O_{\theta,\xi,M}(NT^{-M}).
\end{equation}
Thus the two mixed correlations disappear before estimating the remaining signed product.
\end{proposition}
\begin{proof}
We show that $\mathcal S(\beta,\delta_0)$, $\mathcal S(\beta_0,\delta)$ and $\mathcal S(\beta_0,\delta_0)$ each equal $\mathcal M_j$ up to the stated error. For the first, write
\begin{equation}
 c_q(d)=\sum_{s\mid(q,d)}s\mu(q/s).
\end{equation}
This imposes $ab\equiv N\bmod cs$. Here $c$ is rough and coprime to $N$, $s\le 2Q$ and $(s,c)=1$. If $(s,N)>1$ the sum vanishes. Otherwise use convolution Bombieri--Vinogradov \cite[Theorem 16]{tao} for $\alpha*\beta$ up to a constant multiple of $CQ\ll N^{1/2-\xi+\nu}$. To apply the theorem group one prime interval against the remaining factors. Both groups have support bounds at least $N^\theta$, product $O(N)$ and bounded coefficients. Siegel--Walfisz for the single interval follows by differencing endpoints. Removing primes of any extra modulus of polynomial size costs $O(T)$.

For fixed $s$, summation over the permitted $q$ gives
\[
 \sum_{\substack{q\le2Q\\s\mid q}}\frac{s}{\vp(q)}\ll \tau(s)^{O(1)} T^{O(1)} .
\]
Thus the coefficient at each modulus $cs$ is bounded by a power of the divisor function times a power of $T$. The unweighted distribution estimate accepts these coefficients by Cauchy--Schwarz and the trivial discrepancy $O(N/\vp(cs))$. For variable interval endpoints first use a grid of spacing $NT^{-D_1}$, with $D_1$ large according to $M$. Between grid points the cost per modulus is $O(NT^{-D_1}/(cs)+1)$ up to divisor factors. At grid points a product cutoff can be imposed by subdividing all prime intervals into boxes of relative mesh $T^{-D_2}$ and discarding a boundary strip as in Section~\ref{cell}. The strip in the product has length $O(NT^{-D_2})$ and bounded multiplicity. All polynomial grid costs are absorbed by the arbitrary logarithmic saving. This permits partial summation against $W(x/N)g_D((N-x)/c)$. The correction from products sharing a prime with $c$ in the principal average costs $O(N^{1-\theta+o(1)})$ after summation, by the bound for multiples of each such prime.

The resulting factor at fixed $c$, after extracting $1/\vp(c)$, is
\begin{equation}\label{sing}
 \sum_{q\in\mathcal Q}\frac{\mu(q)}{\vp(q)}
 \sum_{\substack{s\mid q\\(s,N)=1}}\frac{s\mu(q/s)}{\vp(s)}
 =\sum_{q\in\mathcal Q}\frac{\mu^2(q)c_q(N)}{\vp(q)^2}=\Sg+O(N^{-\nu/2+o(1)}).
\end{equation}
For the first equality compare prime factors of each squarefree $q$. All omitted denominators exceed $Q$. For the tail insert $q^{1/2}$ into the absolute series. The product is bounded outside $N$ and at most $N^{o(1)}$ over $p\mid N$, by splitting at a sufficiently large constant. Since $\vp(c)/c=1+O_\theta(N^{-\theta})$, ordinary partial summation in $c$ and in the two prime products gives $\mathcal M_j$. For the second mixed term interchange the sides.

For the double model fix $a,c$ coprime. Noncoprime pairs do not occur since both are coprime to $N$. The two divisibility tests $s\mid b$, $t\mid d$ have density $\one_{(s,t)\mid N}/[s,t]$ along the progression of step $(c,-a)$, where $[s,t]$ denotes the least common multiple. Indeed $(ac,st)=1$. The rounding cost after partial summation is $O(ACQ^2 N^{o(1)})=o(NT^{-M})$, since the sum of the absolute divisor coefficients per side is $Q N^{o(1)}$ at most. The density calculation is equivalently the complete average of $c_q(b)c_{q'}(d)$ along that progression. A fraction $h/q$ can pair only with $h'/q'$ satisfying $ch/q-ah'/q'\in\mathbb Z$. Thus $q=q'$ and $ch\equiv ah'\bmod q$. Summing the constant phases gives $c_q(N)$ since multiplication by $a$ or $c$ permutes the units. We obtain \eqref{sing} times
\begin{equation}
 \sum_{(a,c)=1}\frac{\alpha(a)\gamma(c)}{ac}
 \int W(x/N)g_B(x/a)g_D((N-x)/c)\dd x .
\end{equation}
The coprimality restriction can now be dropped at cost $O(N^{1-\theta+o(1)})$ by summing $1/s^2$ over shared primes $s>N^\theta$ and using the bounded reciprocal masses. Partial summation yields the same main term. Expansion proves \eqref{double}.
\end{proof}

\section{Evaluation of the main term}\label{onevar}
We evaluate the sum of the cell main terms before passing to the limit in either cutoff. The weight in \eqref{swweight} is a sum of two products, each of which separates into functions of the individual summands.

\subsection{Comparison with independent means}
For fixed $\theta,\xi$ the real densities of the recombined products can be evaluated uniformly on $\Ip$. To see this, for $j$ prime variables put $t_i=\log u_i/T$ and $x=\prod_i u_i$. The product measure, divided by $j!$ when all permutations are counted, becomes
\begin{equation}\label{slice}
 \frac{\dd x}{j!T}\frac{\dd t_1\cdots\dd t_{j-1}}{t_1\cdots t_j},
 \qquad \sum_i t_i=\frac{\log x}{T},\qquad t_i\ge\theta.
\end{equation}
For an ordered list use its ordered chamber without the factorial. Recombine the cells into their original domains first, with the integrated boundary error of Section~\ref{cell}. All tests on a proper subset of the coordinates have faces of bounded measure at fixed cutoffs. Replacing $\log x/T$ by one moves each such face by $O_\theta(\log L/T)$, and changes the bounded smooth integrands by $O_\theta(\log L/T)$. The same estimate applies to comparisons between different subsets unless the comparison is constant on the slice, in which case it is redundant. For a single prime the density is simply $1/\log x$.

In particular, up to $o_{\theta,\xi}(1/T)$ the density on the central interval of each restricted product weight is constant. Its value is its ordinary interval mean to the same precision, by the prime number theorem in each variable. For the latter assertion one may use \eqref{pnt:cells} with an arbitrary power of $T$ and the same boundary count. Primes dividing $N$ have negligible cost under the roughness restriction. The two product integrals in $\mathcal M_j$ are independent, so no exclusion of a shared prime is needed in them. The orientation of a cell does not affect the integral since $W$ is symmetric.

The following estimates allow us to remove the cutoffs in the means. By \eqref{smoothmean}, counting multiples gives $\overline{U_{f_0}}=o(1/T)$ since $f_0'(0)=0$. Also $\overline V=o(1/T)$. In fact the marker primes exceed the support of every prime in $Z$. Thus on expanding $Z(1-J)$ the main coefficient is the divisor mean of $Z$ times $1-h^{-1}\sum_{N^{0.13}<s\le N^{0.16},\,s\ {\rm prime}}1/s=O(TN^{-0.13})$, with rounding cost $O(N^{0.40+o(1)})$ before division by $|\Ip|$. We use the unrestricted convention from Section~\ref{cell}. Since $U_{f_0}=1$ at primes of $\Ip$,
\begin{equation}
 T\,\overline{U_{f_0}\one_{\rm composite}}=-1+o(1).
\end{equation}
Both corrected weights on the second side vanish at those primes.

For the first side the mean cost of discarding $\Pl(n)\le N^\theta$ in $|U_{f_0}|$ is $O(\sqrt\theta/T)$. Indeed use \eqref{forcedm} with all primes to $N^{b_1}$ and means $1/p$. On $N^{s/2}<\Pl(n)\le N^s$ the square mean is $O(s^2/T)$ by summation of the forced estimates, with rounding cost at most $N^{2b_1+\theta+o(1)}$ before normalization. The proportion on this band is $O(1/(sT))$ by the square majorant in the proof of \eqref{roughmass} with only the first argument, or by the trivial bound when $N^{s/2}<2$. Cauchy--Schwarz and the geometric sum over $s=\theta 2^{-j}$ give the claim. By \eqref{forcedm} with means $1/p$ the unrestricted divisor mean of $Z$ is $O(1/T)$, and summing the forced estimates bounds its cost on the discarded set by $O(\theta^2/T)$. These bounds also apply to $|V|$ since $|V|\ll Z$. The other unsigned absolute weights $\mathsf H,|\mathsf G|,|\mathsf K|$ are supported on integers with least prime factor exceeding $N^\theta$ and have means $O(1/T)$.

The lower divisor cuts in \eqref{ranges} discard no nonzero composite terms, by the argument proving Proposition~\ref{long}, now with all primes allowed in $Z$. For the upper cuts, fix a rough divisor $u\in[N^{1/2-\xi},\sqrt N]$. Its rough complement has at most $O_\theta(N/(uT))$ possibilities by the one-variable upper square. The reciprocal sum over $u$ in the proof of \eqref{strip} gives mean cost $O_\theta((\xi+1/T)/T)$. Repeated primes on the rough support cost $o_\theta(1/T)$ in the means. Consequently
\begin{align}
 \sum_jw_j\mathcal M_j
 &=X_N\left\{c_-+O(\sqrt\theta)+O_\theta(\xi)+o_{\theta,\xi}(1)\right\},\label{mainmeans}\\
 c_-&=\lim_{N\to\infty}\left(T\overline{\mathsf G}
   -\tfrac12(T\overline{\mathsf H})(T\overline{\mathsf K})\right).
\end{align}
Here the minus sign before $U_{f_0}$ in \eqref{swweight} cancels its negative composite mean. The next calculation establishes the existence of the limit.

\subsection{The signed density}
For $u>0$ define $r_1(u)=\one_{u\ge1}$ and for $j\ge2$ set
\begin{equation}
 r_j(u)=\frac1{j!}\int_{\substack{t_1+\cdots+t_j=1\\ t_i\ge1/u}}
 \frac{\dd t_1\cdots\dd t_{j-1}}{t_1\cdots t_j},\qquad
 R_-(u)=\sum_{j\ge1}(-1)^jr_j(u).
\end{equation}
The sum is finite. For $u>1$ away from the integer endpoints, differentiating at the $j$ faces gives $r_j'(u)=r_{j-1}(u-1)/(u-1)$. Hence $R_-(u)=-\rho_{\mathrm{Dick}}(u-1)$ for $u\ge1$, where the Dickman function is given by
\begin{equation}
 \rho_{\mathrm{Dick}}(v)=1\quad(0\le v\le1),\qquad
 v\rho_{\mathrm{Dick}}'(v)=-\rho_{\mathrm{Dick}}(v-1)\quad(v>1).
\end{equation}
Indeed $R_-=-1$ on $[1,2]$ and the recurrences agree on every subsequent interval. Positivity and monotonicity follow by induction from the differential equation and $v\rho_{\mathrm{Dick}}(v)=\int_{v-1}^v\rho_{\mathrm{Dick}}(t)\dd t$.

The integral \eqref{slice} gives $T\overline{\mathsf K}\to-\rho_{\mathrm{Dick}}(3)$ and $T\overline{\mathsf H}\to J_H$ of \eqref{chen:JH}. For the latter the two larger factors are ordered, and their integral at fixed first coordinate $u$ equals $\log(2-3u)/(1-u)$. For $\mathsf G$ the unrestricted signed contribution is $-\rho_{\mathrm{Dick}}(9)$. Selecting one marked prime of exponent $t$ introduces its sign $-1$, the measure $\dd t/t$ and the residual signed density $R_-(10(1-t))/(1-t)$. This gives
\begin{equation}\label{cminus}
 c_-=-\rho_{\mathrm{Dick}}(9)
 -\frac12\int_{1/10}^{1/3}\rho_{\mathrm{Dick}}(9-10t)\frac{\dd t}{t(1-t)}
 +\frac{J_H}{2}\rho_{\mathrm{Dick}}(3).
\end{equation}

For an elementary upper bound put $z=(v-2)/v$ in the integral for $\rho_{\mathrm{Dick}}(3)$. Then
\begin{equation}
 \rho_{\mathrm{Dick}}(3)=1-\log3+\int_2^3\frac{\log(v-1)}{v}\dd v
 =1-\log3+2\int_0^{1/3}\frac{\operatorname{arctanh}z}{1-z}\dd z .
\end{equation}
With $t=1/3$, truncate $\operatorname{arctanh}z$ after degree five and $(1-z)^{-1}$ after degree nine. The two remainders are at most $9z^7/56$ and $3z^{10}/2$, respectively. Bounding the other factors by $(1-z)^{-1}\le3/2$ and $\operatorname{arctanh}z\le9z/8$, and using the first ten terms of $\log3=2\operatorname{arctanh}(1/2)$, gives the rational comparison
\begin{equation}
 \rho_{\mathrm{Dick}}(3)
 \le 1-2\sum_{j=0}^9\frac{2^{-2j-1}}{2j+1}
 +2\sum_{j=0}^2\sum_{k=0}^9\frac{t^{2j+k+2}}{(2j+1)(2j+k+2)}
 +\frac{27}{8}\left(\frac{t^8}{56}+\frac{t^{12}}{12}\right)
 <\frac{4861}{10^5}.\label{rhocert}
\end{equation}
The first two terms in \eqref{cminus} are nonpositive. By \eqref{Jcert} and \eqref{rhocert},
\[
 c_-\le\tfrac12 J_H\rho_{\mathrm{Dick}}(3)
 <\tfrac12(0.490996)(0.04861)=0.01193365778<0.011934 .
\]

\section{The remaining signed sum}\label{end}
\begin{proof}[Proof of Theorem~\ref{target}]
Equation \eqref{diff} and Proposition~\ref{chen:unsigned} prove \eqref{twobounds}. Insert \eqref{cellsum} into \eqref{longerror}. Proposition~\ref{both} gives the main terms in \eqref{mainmeans} and the correlations of centered sequences. Apply Proposition~\ref{jointprop} to the latter in each cell. All errors are summable because the number of cells is a fixed power of $T$ and we take the exponent of the logarithmic saving in \eqref{double} after choosing the partition. This proves \eqref{reduction}. The edge assertion follows from \eqref{outer}, and the sparse deletions follow from Proposition~\ref{unequal}, \eqref{main} and \eqref{bvset}.
\end{proof}

One can retain the sieve constants without rounding. Put $d_0=2(\log2-K_0-J_H)$, with the integrals of Proposition~\ref{chen:unsigned}. For fixed cutoffs the preceding proof gives
\begin{equation}\label{finalbound}
 \frac{2R_c(N)}{X_N}
 \ge d_0-c_--\frac{\Res_N^\circ(\theta,\xi)}{X_N}
       -O(\sqrt\theta)-O_\theta(\xi)-o_{\theta,\xi}(1).
\end{equation}
Only an upper bound on the signed sum is needed.

The normalization in \eqref{goal} is independent of the auxiliary choices. In fact, by \eqref{abs} and \eqref{exactmain}, $E'=O(X_N)$. Write $b(\theta,\xi)$ for the innermost upper limit in \eqref{goal}. Equation \eqref{reduction} gives
\begin{equation}
 \left|b(\theta,\xi)-\left(
 \limsup_{\substack{N\to\infty\\2\mid N}}\frac{E'}{X_N}-c_-\right)\right|
 \le C\sqrt\theta+C_\theta\xi .
\end{equation}
Letting $\xi$ and then $\theta$ decrease to zero proves
\begin{equation}\label{invariant}
 \mathcal B=\limsup_{\substack{N\to\infty\\2\mid N}}\frac{E'}{X_N}-c_- .
\end{equation}
Thus enlarging the set of deleted frequencies within the proved ranges simplifies the expression for $\mathcal B$ while preserving its value.

\begin{corollary}[A necessary condition for a small prime count]\label{concentration}
Suppose $R_c(N)=o(X_N)$ along a sequence of even integers tending to infinity. Choose $\theta$ sufficiently small and then $\xi$ sufficiently small in terms of $\theta$. For a cell $j$ write $p_j=\log_N A_j$, $r_j=\log_N C_j$ and
\begin{equation}
 \omega_j=\min\{r_j,\ p_j/2,\ (p_j+r_j)/4,\ (1-p_j-r_j)/3\}.
\end{equation}
There are constants $C_1,B_1>0$ such that, for each fixed $0<\epsilon<\xi/2$ and every sufficiently large $N$ in this sequence, some cell $j=j(N)$ has more than $\max(N^{\omega_j-\epsilon},N^{1/156})$ distinct integers $N^\kappa<k\le C_1 A_j$ satisfying
\begin{equation}\label{manypos}
 2w_j\Re\K_{b^*,j}(k;F_j^\circ,G_j^\circ)
 \ \ge\ \frac{X_N}{A_j T^{B_1}} .
\end{equation}
The sign in this statement includes the cell weight.
\end{corollary}
\begin{proof}
By \eqref{finalbound}, for these cutoffs the sum in \eqref{newsum} is at least $0.30X_N$ along the sequence for large $N$. Pair $k$ and $-k$ by conjugation. The tail beyond $C_1 A_j$ in each cell is negligible by \eqref{stripk} for some fixed $C_1$. There are at most $T^{B_1-1}$ cells for sufficiently large fixed $B_1$. Thus in one cell the paired sum is at least $0.29 X_N/T^{B_1-1}$. The terms below the threshold in \eqref{manypos} contribute at most $C_1 X_N/T^{B_1}$. If at most $\max(N^{\omega_j-\epsilon},N^{1/156})$ terms met the threshold, their sum would be $O(N^{1-\eta})$ by \eqref{main} and \eqref{crit} or by Theorem~\ref{BVsave}\textup{(ii)}, since $w_j=O_\theta(1)$. This contradicts the lower bound for the cell. The exponents have a uniform margin since \eqref{scales} gives $\omega_j\ge 2\xi/3-o(1)$.
\end{proof}

\newpage
\begin{problem}
Prove the one-sided estimate $\mathcal B<d_0-c_-$ for the signed sum in \eqref{goal}.
\end{problem}
For comparable short factors, after all the restrictions above there can still be a set of order $A$ potential frequencies. With $H$ of this size the term $\sqrt{H/C}$ in \eqref{main} alone is of order one. The sampling bound \eqref{kernel} also permits size $N^{1+o(1)}$ for spectra of full energy. Neither controls the surviving sum at the scale of \eqref{finalbound}. The unresolved estimate involves the signs of these interior frequencies together with the coefficients $w_j$ of the different cells.

\end{document}